\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,graphicx,booktabs,microtype,array}
\usepackage[letterpaper,textwidth=384pt,textheight=621pt,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194969}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\title[Joint recovery of ordered roots]{Power sums and sharp joint recovery\\ of ordered nonnegative roots}
\author{Feiyan (Luka) Luo}
\address{Independent researcher, Luxembourg}
\date{31 December 2026}

\begin{document}
\begin{abstract}
Let two lists of $n$ nonnegative real numbers have the same power
sums of orders $1,\ldots,k$, where $k<n$. How different can they be?
Let $F(n,k)$ be the largest possible ratio of the two maxima and
put $s=n-k$. We prove that
$\cosh(k\operatorname{arcosh}(2F(k+s,k)-1))=2s+O(\min\{k,\sqrt{s\log(2s)}\})$
for all $k$ and $s$. The bound with error $O(k)$ was obtained
independently by Ahmed; the second bound gives
$F-1\sim\log^2s/(4k^2)$ whenever $s\to\infty$ with $\log s=o(k)$,
and for each fixed $s$ we show that $k^2(F-1)$ converges. In the
exact formula for $F(n,k)$ as a maximum over integer compositions,
also due to Ahmed, we show that the optimal composition is
nonincreasing and, for fixed $s$, eventually unique. We then determine, up to absolute
constants in the excess over one, the extremal ratio at every rank
$j\le k$, and the best factor to which the $j$ largest entries can
be recovered simultaneously by a single list that fits the data;
requiring such a feasible list costs at most a constant factor in
the excess over one. The last sections treat weighted power sums,
coordinate constraints and the topology of the fibers. The results
concern the information in the data and not algorithms. The
endpoint law, the exact formula and the limit at fixed $s$ are
formalized in Lean~4 with Mathlib. The laws at other ranks are
formalized in one range of the parameters, and in the other range
under explicit hypotheses that are proved here in writing. The
ordering and uniqueness results and most of the topological results
are not formalized.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

\subsection{The problem}
Let $X$ and $Y$ be two lists of $n$ nonnegative real numbers with
the same power sums
\[
        \sum_{i}X_i^p=\sum_iY_i^p\qquad(1\le p\le k).
\]
If $k\ge n$ the lists coincide up to order, by Newton's identities.
If $k<n$ they need not, and the question is how far apart they can
be. By Newton's identities again, the data are the first $k$
coefficients below the leading one of the monic polynomials with
roots $X$ and $Y$, so the question is how well the top coefficients
of a real-rooted polynomial with nonnegative roots determine its
roots.

For the largest root this question was raised and studied by Anari,
Oveis Gharan, Saberi and Srivastava \cite{AOSS}, motivated by the
algorithmic use of interlacing families, where the largest root of
a polynomial has to be estimated from a few of its coefficients.
They prove that for $k>\log n$ the top $k$ coefficients determine
the largest root up to a factor $1+O(((\log n)/k)^2)$
\cite[Theorem~3.1]{AOSS}, with an efficient algorithm, and that a
factor $1+\Omega(((\log(2n/k))/k)^2)$ cannot be avoided in general
\cite[Theorem~3.2]{AOSS}; for $k\le\log n$ the factors are
$n^{1/k}$ and $n^{\Omega(1/k)}$. The case $n=k+1$ is the ideal
Prouhet--Tarry--Escott problem over the nonnegative reals, for which
the exact extremal ratio of the two maxima was determined recently
\cite{Werby}.

We determine the extremal ratio of the two maxima for all $n$ and
$k$ by one formula, describe the extremal configurations exactly,
and then treat every other rank and the simultaneous recovery of
several of the largest entries.

\subsection{Results}
Let $F(n,k)$ be the largest value of $\max X/\max Y$ over pairs of
lists as above with $\max Y>0$, and write $s=n-k$ for the
\emph{slack}.

\begin{maintheorem}[Endpoint law]\label{main:A}
There is an absolute constant $C$ such that for all integers
$k,s\ge1$,
\[
 \Bigl|\cosh\bigl(k\,\operatorname{arcosh}(2F(k+s,k)-1)\bigr)-2s\Bigr|
       \le C\min\bigl\{k,\sqrt{s\log(2s)}\bigr\}.
\]
\end{maintheorem}

Equivalently, $T_k(2F-1)=2s+O(\min\{k,\sqrt{s\log(2s)}\})$, where
$T_k$ is the Chebyshev polynomial. The theorem covers all regimes at
once (Corollary~\ref{cor:omega-asymptotics}). If $s\to\infty$ and
$\log s=o(k)$, then $F-1\sim\log^2s/(4k^2)$. If $(\log s)/k\to c$,
then $F\to(1+\cosh c)/2$. If $k=o(\log s)$, in particular if $k$ is
fixed, then $F\sim(4s)^{1/k}/4$. If $s$ is bounded, then
$F-1\asymp_s k^{-2}$. The parameter that governs the problem is thus
the slack $s$ and not the length $n$.

A two-sided bound of this form with error $O(k)$, with explicit
constants, was proved independently by Ahmed \cite{Ahmed}, whose
preprint appeared first. The new part of Theorem~\ref{main:A} is the
error $\sqrt{s\log(2s)}$, which matters when $s$ is much smaller
than $k$. The next statement was also obtained independently by
Ahmed \cite[Theorem~1.2]{Ahmed}. Section~\ref{sec:related} describes
the overlap in detail.

\begin{maintheorem}[Exact formula]\label{main:B}
For positive reals $h_0,\ldots,h_k$ the system
\[
  \sum_{i=0}^k(-1)^ih_i\int_{x_{i+1}}^{x_i}z^j\,dz=0
     \quad(0\le j<k),\qquad 1=x_0>x_1>\cdots>x_k>x_{k+1}=0,
\]
has exactly one solution $x(h)$, and
\[
   F(k+s,k)=\max\Bigl\{\frac1{x_1(h)}:\ h\in\mathbb N_+^{k+1},\
            h_0=1,\ \textstyle\sum_ih_i=k+s\Bigr\}.
\]
Every extremal pair of lists arises in this way: the two lists are
supported on alternate points among $x_0,\ldots,x_{k+1}$, with
multiplicities $h_0$, $h_{i-1}+h_i$ and $h_k$. In particular
$F(k+1,k)=\sec^2(\pi/(2k+2))$.
\end{maintheorem}

\begin{maintheorem}[Structure of the optimizers]\label{main:C}
In the maximum of Theorem~\ref{main:B} the heights are nonincreasing,
$h_1\ge\cdots\ge h_k$, so that only the partitions of $s-1$ into at
most $k$ parts have to be compared. For each fixed $s$ the limit
$c_s=\lim_{k\to\infty}k^2(F(k+s,k)-1)$ exists, with $c_1=\pi^2/4$
and $4c_s=\log^2(4s)+o(1)$ as $s\to\infty$, and for all
sufficiently large $k$ the optimal heights are unique and are
obtained from one finite pattern by appending ones.
\end{maintheorem}

For $s=1$ there is only one composition and the value of $F$ is
exact \cite{Werby}; for $s=2$ the unique optimal composition was
found, for every $k\ge2$, by Ahmed \cite[Theorem~4.5]{Ahmed}.

For the other ranks write $X_{(i)}$ for the $i$th largest entry of
a list and let $F_j(n,k)$ be the supremum of $X_{(j)}/Y_{(j)}$ over
pairs of lists of $n$ nonnegative reals with equal power sums of
orders $1,\ldots,k$ and $Y_{(j)}>0$. For joint recovery, call a
vector of power sums \emph{admissible} if it comes from some list
of $n$ nonnegative reals, and call such lists \emph{feasible} for
it. A list $Z$ recovers the $j$ largest entries within the factor
$\rho$ if $X_{(i)}\le\rho Z_{(i)}$ and $Z_{(i)}\le\rho X_{(i)}$ for
all $i\le j$ and all feasible $X$. Let $\mathcal R_j(n,k)$ be the
infimum of the $\rho$ such that for every admissible vector some
\emph{feasible} list $Z$ has this property. Put $L=\log(2s)$.

\begin{maintheorem}[Every rank]\label{main:D}
For $1\le j\le k<n$ and $m=k-j+1$,
\[
   F_j(n,k)-1\asymp
    \begin{cases}
       \dfrac{L(j+L)}{km},& m\ge L,\\[6pt]
       s^{1/m},&m<L,
    \end{cases}
\]
with absolute constants. For $k<j\le n$ the ratio is unbounded.
\end{maintheorem}

\begin{maintheorem}[Joint recovery by one feasible list]\label{main:E}
For $1\le j\le k<n$ and $d=k-j+1$,
\[
   \mathcal R_j(n,k)-1\asymp
    \begin{cases}
      \dfrac{L(j+L)}{kd},& d\ge L,\\[6pt]
      s^{1/(2d)},&d<L .
    \end{cases}
\]
\end{maintheorem}

If $Z$ is not required to be feasible, the best factor is exactly
$\sqrt{\max_{i\le j}F_i(n,k)}$; for $j=1$ this was noted in
\cite{Ahmed}. Comparing Theorems~\ref{main:D} and~\ref{main:E},
insisting that the estimate be itself a list with the given power
sums costs at most a constant factor in the excess over one.

Theorems~\ref{main:A} and~\ref{main:B} are
Theorems~\ref{th:omega-endpoint} and~\ref{th:omega-exact};
Theorem~\ref{main:C} combines Theorems~\ref{th:omega-fixed},
\ref{th:omega-strip} and~\ref{th:omega-sorting};
Theorems~\ref{main:D} and~\ref{main:E} are
Theorems~\ref{th:omega-ranklaw} and~\ref{th:omega-joint}, with
exact finite formulas for $F_j$ in Theorem~\ref{th:omega-order}.
The last two sections concern weighted power sums. For positive
weights and real exponents, the set of ordered lists with
prescribed data, cut by arbitrary coordinate boxes, is contractible
when it is nonempty and depends continuously on the data
(Theorem~\ref{th:omega-boxes}). For exponents $1,\ldots,k$ and
rank weights within a bounded factor of each other, there is an
exact formula at every rank and the laws of Theorems~\ref{main:D}
and~\ref{main:E} persist (Theorem~\ref{th:omega-allweighted}). All
results concern the information contained in the data; we do not
give algorithms.

\subsection{Relation to earlier work}\label{sec:related}
\emph{The largest root from the top coefficients.} The results of
Anari, Oveis Gharan, Saberi and Srivastava \cite{AOSS} were recalled
above. Their lower bounds are stated in terms of $n$ and leave a
gap of a factor $\log^2n$ in the excess when $n-k$ is small; their
lower bound of order $n^{1/k}$ for fixed $k$ is conditional on the
girth conjecture of Erd\H os. They also give efficient algorithms,
which we do not.

\emph{The preprint of Ahmed.} While this work was being completed,
Ahmed \cite{Ahmed} made public a study of the same extremal ratio
(denoted $R^*$ there). The two works were carried out
independently and at the same time, and Ahmed's preprint was made
public first. The overlap is as follows.
\begin{itemize}
\item \cite[Theorem~1.1]{Ahmed} proves
$2s+1\le T_k(2F(k+s,k)-1)\le 2s+2k-1$ for all $1\le k<n$. This is
Theorem~\ref{main:A} with the minimum replaced by $k$, and with
explicit constants that we do not match. For fixed $k\ge2$ it also
gives $F=4^{1/k-1}n^{1/k}+\frac12+O_k(n^{-1/k})$, which for fixed
$k$ is sharper than the third regime of
Corollary~\ref{cor:omega-asymptotics} and removes the conjecture
from the lower bound of \cite{AOSS}. What Theorem~\ref{main:A} adds
is the bound $\sqrt{s\log(2s)}$, which is of smaller order when
$s\log(2s)=o(k^2)$. The two sides of \cite[Theorem~1.1]{Ahmed}
already give $F-1\sim\log^2s/(4k^2)$ when $\log(s+k)\sim\log s$;
they differ by a constant factor in $F-1$ when $s=k^{c}$ with
$0<c<1$, and by a factor of order $\log^2k$ when $s$ is bounded.
In the last case the order $F-1\asymp_sk^{-2}$ can also be deduced
from the concavity proved in \cite{Ahmed}, although it is not
stated there.
\item \cite[Theorem~1.2]{Ahmed} describes all local maxima of the
ratio by integer compositions, with the multiplicities of
Theorem~\ref{main:B} and the count $\binom{n-2}{k-1}$ of
Theorem~\ref{th:omega-exact}, proves that the system has a unique
solution for positive real heights, and proves that the ratio is
strictly increasing in each height and, for $k\ge2$, has negative
definite Hessian; \cite[Lemma~4.3]{Ahmed} proves that the mixed
second derivatives are positive. Thus Theorem~\ref{main:B}, the
last assertion of Theorem~\ref{th:omega-negative} and the
positivity in Theorem~\ref{th:omega-mixed} are in \cite{Ahmed}. We
include proofs, since later sections use the formulas obtained in
them.
\item For $s=1$ the exact value is recorded in \cite{Ahmed}, and
\cite[Theorem~4.5]{Ahmed} shows that for $s=2$ and every $k\ge2$
the maximizer is unique, with $(h_1,\ldots,h_k)=(2,1,\ldots,1)$.
At $s=2$ this is stronger than the uniqueness for large $k$ in
Theorem~\ref{main:C}. It is also shown there that there are at most
$2^{k-1}$ maximizing compositions in general.
\item The remark that an unrestricted two-sided estimate of the
largest entry has best factor $\sqrt{F}$ is in the introduction of
\cite{Ahmed}.
\end{itemize}
The preprint \cite{Ahmed} contains results that we do not have: the
classification of the cases of equality in the upper bound
\cite[Theorem~1.3]{Ahmed}; estimates of the deficit from that bound
in terms of the distance of the ideal multiplicities from the
integers \cite[Section~5]{Ahmed}; and the extension of the
description of local maxima to distinct positive real exponents
\cite[Corollary~4.2]{Ahmed}. It states that the growth of the order
$k$ is studied in a separate manuscript, which we have not seen.
The following results of the present paper are not in
\cite{Ahmed}, and we have not found them elsewhere: the sharp law
for small slack and the constants $c_s$ for $s\ge2$; the
monotonicity of the optimal heights; their eventual uniqueness for
$s\ge3$; and all the results at ranks other than the first, in
particular Theorems~\ref{main:D} and~\ref{main:E} and the results
on weighted fibers.

\emph{The ideal case.} For $n=k+1$ the inequality
$\max Y/\max X\ge\cos^2(\pi/(2k+2))$ was proposed by Chen
\cite{Chen} in a survey of the Prouhet--Tarry--Escott problem and
proved, with the cases of equality, by Werby \cite{Werby}. The
extremal pair is the Chebyshev pair used in
\cite[Theorem~3.7]{AOSS}.

\emph{An earlier construction.} In \cite[Lemma~6.2]{Luo27} we
constructed two lists of length $r+O(\sqrt r)$ with equal power
sums through order $r$ whose maxima differ by the factor
$1+\log^2(r)/(256r^2)$, and asked for the exact extremal gap for
every length and order \cite[Section~14, Problem~6]{Luo27}. The
exact gap is given by Theorem~\ref{main:B}, which is also Ahmed's,
and its asymptotics by Theorem~\ref{main:A}. For length
$r+c\sqrt r$ with fixed $c>0$ the extremal factor is
$1+(1+o(1))\log^2(r)/(16r^2)$, and the lower bound in this
statement already follows from \cite[Theorem~1.1]{Ahmed}.

\emph{Vandermonde maps and hyperbolic polynomials.} The set of
lists with prescribed power sums is a fiber of the Vandermonde map,
studied since Arnold, Givental and Kostov
\cite{Arnold,Givental,Kostov}. The contractibility of such fibers in
the ordered chamber, for positive weights, is attributed to Kostov
\cite{Kostov}; we know this result through later accounts. For the
nonnegative ordered chamber and general exponents see Acevedo,
Blekherman, Debus and Riener \cite{ABDR}, who prove among other
things that the fibers are connected. What
Theorem~\ref{th:omega-boxes} adds, as far as we could determine, is
the intersection with coordinate boxes, the continuity in the data
and the monotone paths; this literature is large and our search in
it was limited. Related extremal problems for one further power sum
on the simplex are treated by Sadahiro \cite{Sadahiro,Sadahiro2}.
For $k=2$, bounds for the $j$th largest entry in terms of the first
two power sums are classical \cite{Samuelson,WS}.

\emph{Tools.} The ordering theorem uses polarization of plane
domains and its effect on Green functions and conformal radius; see
\cite{Betsakos}.

\subsection{Methods}
The upper bound in Theorem~\ref{main:A} studies the difference of the
counting functions of the two lists. This step function is
orthogonal to all polynomials of degree less than $k$, so it has at
least $k+1$ sign changes; we split it into a part bounded by one and
a residual whose total variation is at most $2(s-1)$, and test both
against a polynomial that is bounded on $[0,1]$. The lower bound
extrapolates by Lagrange interpolation at the Chebyshev extrema and
rounds the resulting real weights to integers. The exact formula
comes from the observation that an extremal pair is determined by
its multiplicities through the \emph{height system} of
Theorem~\ref{main:B}, whose solution depends monotonically on the
heights. For fixed slack the system has a scaling limit, a
differential system on an interval, which gives the constants
$c_s$. The ordering and uniqueness statements of
Theorem~\ref{main:C} use a conformal representation: the quantity to
be maximized is governed by the conformal radius of a star-shaped
domain built from the heights, to which polarization applies. The
same representation turns the angles of the height system into
harmonic measures of unions of sectors, and estimates of these
harmonic measures are the core of Theorems~\ref{main:D}
and~\ref{main:E}. Joint recovery rests in addition on a topological
fact, the \emph{common plateau}: any value between the smallest and
the largest possible entry at a rank is attained by one feasible
list, at a whole interval of ranks if desired.

\subsection{Formal verification and the use of AI}
Theorems~\ref{main:A} and~\ref{main:B} and the
limit in Theorem~\ref{main:C} have been formalized and proved in
Lean~4 with Mathlib. For Theorems~\ref{main:D} and~\ref{main:E} the
range $m<L$, $d<L$ is formalized, and the range $m\ge L$, $d\ge L$
is formalized under the hypothesis that seven explicit estimates of
harmonic measure hold; these are proved here in writing. The
ordering and uniqueness statements of Theorem~\ref{main:C} are not
formalized. Section~\ref{sec:formal} gives the details. The sources
accompany this paper.

This work was produced with extensive use of artificial-intelligence
systems. A statement is given before the references. The paper has
not yet been reviewed by experts, and the search for prior work
reported in Section~\ref{sec:related}, carried out on 31 December
2026, was not exhaustive.

\subsection{Conventions}
Lists may have repeated entries, and $X_{(i)}$ denotes the $i$th
largest entry. Logarithms are natural. We write $A\asymp B$ when
$cB\le A\le CB$ with absolute positive constants, and attach a
subscript when the constants depend on a parameter; in the theorems
this always refers to the excess of a ratio over one. The letters
$s=n-k$ for the slack and $h_i$ for the heights keep their meaning
throughout, and $L=\log(2s)$ from Section~\ref{sec:omega-ranklaw}
on. Other letters, such as $A$, $B$, $D$, $I_i$ and $c$, $C$, are
local to the section in which they appear, and inside a few proofs
$s$, $h$ and $L$ are also used locally, as indicated there.

\subsection{Organization}
Sections~\ref{sec:omega-endpoint} to~\ref{sec:omega-fixed} treat the
largest entry: the endpoint law, the exact formula and the constants
at fixed slack. Sections~\ref{sec:omega-curvature}
to~\ref{sec:omega-sorting} prove the concavity, uniqueness and
ordering statements. Section~\ref{sec:omega-order} gives finite
formulas at every rank, Section~\ref{sec:omega-ranklaw} the sharp law
at every rank and Section~\ref{sec:omega-joint} joint recovery.
Sections~\ref{sec:omega-boxes} and~\ref{sec:omega-allweighted} treat
weighted fibers and prescribed rank weights.
Section~\ref{sec:formal} describes the formalization and
Section~\ref{sec:open} lists open problems.

\section{Equal power sums and a sharp endpoint law}
\label{sec:omega-endpoint}

For \(n,k\ge1\), let \(F(n,k)\) be the largest possible
ratio \(\max X/\max Y\) over two lists of \(n\) nonnegative
reals with \(\max Y>0\) and equal power sums of orders
\(1,\ldots,k\). Repetitions are permitted.
The maximum exists by normalizing \(\max Y=1\), using the
first sum to bound the entries and applying compactness.
By Newton's identities this is also the extremal ratio
for the largest roots of two monic degree \(n\)
polynomials with nonnegative real roots and the same
first \(k\) coefficients below the leading one.
If \(k\ge n\), then \(F(n,k)=1\).
Throughout write \(s=n-k\) in the remaining range, call
\(s\) the \emph{slack}, and use natural logarithms.

\begin{theorem}\label{th:omega-endpoint}
There is an absolute constant \(C\) such that for
all integers \(k,s\ge1\),
\begin{equation}\label{eq:omega-cosh}
 \left|\cosh\big(k\,\operatorname{arcosh}(2F(k+s,k)-1)\big)
                             -2s\right|
       \le C\min\{k,\sqrt{s\log(2s)}\}.
\end{equation}
In particular, uniformly in \(k\), as \(s\to\infty\),
\begin{equation}\label{eq:omega-sharp}
  k\,\operatorname{arcosh}(2F(k+s,k)-1)
     =\log(4s)+O\left(\min\left\{\frac ks,
                                      \sqrt{\frac{\log(2s)}s}\right\}\right).
\end{equation}
At all orders the left side of \eqref{eq:omega-sharp}
is comparable to \(\log(1+s)\) with absolute constants.
\end{theorem}

\begin{corollary}\label{cor:omega-asymptotics}
On \(1\le k<n\), \(s=n-k\),
\[
         F(n,k)-1\asymp
                   \sinh^2\!\left(\frac{\log(1+s)}{2k}\right)
\]
with absolute constants. More explicitly,
\begin{enumerate}
\item For \(s\to\infty\) and \(\log s=o(k)\) one has
\(F(n,k)-1\sim\log^2 s/(4k^2)\). For bounded positive
\(s\), \(F(n,k)-1\asymp k^{-2}\).
\item For \(s\to\infty\) and \((\log s)/k\to c\in(0,\infty)\)
one has \(F(n,k)\to(1+\cosh c)/2\).
\item For \(k=o(\log s)\) one has
\(F(n,k)\sim(4s)^{1/k}/4\), including fixed \(k\).
\end{enumerate}
\end{corollary}

These statements concern the extremal information in the
moments. They do not require an efficient algorithm for
finding feasible lists. For comparison,
Anari, Oveis Gharan, Saberi and Srivastava
\cite[Theorems~3.1--3.3]{AOSS} give algorithmic upper bounds and
information-theoretic lower bounds for the same data.
Their Theorem~3.7 also supplies the basic lower bound
at \(s=1\) used below.

\begin{proof}[Proof of Corollary~\ref{cor:omega-asymptotics}]
Write \(u=k\operatorname{arcosh}(2F(n,k)-1)\).
Then \(F(n,k)-1=\sinh^2(u/(2k))\).
By \eqref{eq:omega-sharp} the parameter \(u\) differs
from \(\log(1+s)\) by a bounded additive term and is
comparable to it.

The order estimate follows using \(\sinh v\asymp v\)
on bounded positive intervals and \(\sinh v\asymp e^v\)
away from zero. The three limits follow from
\eqref{eq:omega-sharp} by the same identity.
\end{proof}

\subsection{An upper bound by separating two kinds of variation}

Normalize \(\max Y=1\), write \(a=\max X>1\)
and \(u=k\operatorname{arcosh}(2a-1)\).
For a real number \(z\) put
\[
  h(z)=\#\{x\in X:x>z\}-\#\{y\in Y:y>z\}.
\]
This integer-valued step function vanishes off \([0,a)\),
has total variation at most \(2n\) on the line, and is
at least one on \((1,a)\). Integrating monomials shows
\[
             \int_{\mathbb R} h(z)p(z)\,dz=0
                        \quad(\deg p\le k-1).
\]
After ignoring zero plateaus and combining successive
plateaus of the same sign there are at least \(k+1\)
alternating sign blocks. Otherwise a polynomial with one
simple root at each separator would have degree at most
\(k-1\), and its sign could be chosen to agree with \(h\)
on every nonzero open plateau. This would contradict
the identity. In particular the sum of the maximum absolute
values over those blocks is at most \(n\), by following
the variation from zero through the alternating extrema
and back to zero.

Clip \(h\) to \([-1,1]\), writing \(h=h_0+h_1\)
with \(h_0\) the clipped part. Both clipping and the
residual are increasing functions of the argument, so
the two total variations sum to that of \(h\).
Integrality and the sign count give
\[
               \operatorname{Var}(h_0)\ge2(k+1),
        \qquad \operatorname{Var}(h_1)\le2(s-1).
\]

Consequently, if \(P\) is a polynomial of degree at most
\(k\), bounded in absolute value by one on \([0,1]\)
and nondecreasing on \([1,a]\), then
\begin{equation}\label{eq:omega-variation}
     P(a)-P(1)
      \le -\int_0^1 h P'
      \le \operatorname{Var}_{[0,1]}(P)+2(s-1).
\end{equation}
Indeed \(P'\) is an allowable test. For the contribution
of \(h_0\) use its pointwise bound. For \(h_1\) integrate
by parts on the entire line against \(P\) extended
constantly outside \([0,1]\). This uses only its remaining
variation and includes boundary jumps.

Let \(T_j\) denote the Chebyshev polynomial satisfying
\(T_j(\cos\theta)=\cos(j\theta)\).
The choice \(P(z)=T_k(2z-1)\) already yields
\begin{equation}\label{eq:omega-easy}
                \cosh u\le 2s+2k-1 .
\end{equation}
To reduce the error when \(k\) is large, use for any
integer \(1\le m\le k+1\) the polynomial
\[
          B_m(z)=\frac{T_m(2z-1)-1}{2m^2(z-1)},\qquad
          P(z)=B_m(z)T_{k-m+1}(2z-1).
\]
In the coordinate \(z=(1+\cos\theta)/2\) we have
\(B_m=(\sin(m\theta/2)/(m\sin(\theta/2)))^2\),
with the continuous value one at zero angle. This gives
the required bounds on \([0,1]\). On \([1,\infty)\)
both factors are nonnegative and nondecreasing, with
\(B_m\ge1\): the expansion of
\(T_m(1+x)\) has nonnegative coefficients since all
its roots in \(x\) are negative. In particular
\(P(a)\ge\cosh((1-(m-1)/k)u)\).

We claim
\(\operatorname{Var}_{[0,1]}(P)\le C(1+k/m)\).
The angular integral of \(B_m\) on \([0,\pi]\) is
\(O(1/m)\) by the bound
\(\min(1,\pi^2/(m\theta)^2)\). Its angular derivative
is \(O(m)\) for \(\theta\le1/m\), by writing the ratio
of sines squared as the squared modulus of an average
of \(m\) exponentials. Beyond \(1/m\) differentiation
gives \(O(1/(m\theta^2)+1/(m^2\theta^3))\).
This derivative has bounded integral in absolute value.
The claim follows from the product rule.

For \(u\ge1\) take \(m=1+\lfloor k/\sqrt{s u}\rfloor\).
By \eqref{eq:omega-variation},
\[
       e^{-\sqrt{u/s}}\cosh u
          \le\cosh((1-(m-1)/k)u)
          \le 2s+C(1+\sqrt{s u}).
\]
First this implies \(u=O(\log(2s))\), since for
\(u\ge4\) the left side is at least \(e^{u/2}/2\)
while the right side is \(O(s(1+u))\).
Putting this back in the bound gives
\[
                   \cosh u\le 2s+C'\sqrt{s\log(2s)} .
\]
The case \(u<1\) is automatic. Together with
\eqref{eq:omega-easy} this proves the upper half of
\eqref{eq:omega-cosh}.

\subsection{Integer pairs for small residual functionals}

We next give a rounding lemma. Its use of intervals
symmetric in the angular variable controls the sum of
the off-diagonal errors independently of \(k\).

Set \(z(\theta)=(1+\cos\theta)/2\), and
\(\theta_i=(i-1/2)\pi/k\), \(1\le i\le k\).
Let \(\mathcal S_k\) be the linear span of
\(\sin\theta,\ldots,\sin(k\theta)\).

For \(1\le i\le k\) define
\[
 C_i(\theta)=
       \frac{(-1)^{i-1}\sin\theta\,\cos(k\theta)}
                    {k(\cos\theta-\cos\theta_i)} .
\]
At removable singularities take the continuous value.
These are cardinal functions for \(\mathcal S_k\), since
each is sine times a polynomial in cosine of degree
\(k-1\), and \(C_i(\theta_j)=\mathbf1_{\{i=j\}}\).

For \(0<h\le\pi/2\) put
\[
   A_{ij}(h)=\frac1{2h}\int_{-h}^h
                         C_i(\theta_j+v/k)\,dv
\]
and use \(A_{ij}(0)=\mathbf1_{\{i=j\}}\).
There is an absolute \(C_0\) such that
\begin{equation}\label{eq:omega-angular}
       |A_{ij}(h)-\mathbf1_{\{i=j\}}|
           \le \frac{C_0 h^2}{(1+|i-j|)^2}.
\end{equation}
Indeed the integrand equals
\[
 \frac{(-1)^{i+j}\sin v}{2k}
  \left(
   \cot\frac{\theta_j-\theta_i+v/k}{2}
    +\cot\frac{\theta_j+\theta_i+v/k}{2}
  \right).
\]
For \(i\ne j\) the two angles inside the cotangents
stay at distance at least \(c|i-j|/k\) from
\(\pi\mathbb Z\) on this interval. For the second
one use \(\min(i+j-1,2k-i-j+1)\ge1+|i-j|\).
Subtract the value at zero of each cotangent, which
changes no integral since \(\sin v\) is odd. The
derivative of either cotangent with respect to \(v\)
is \(O(k/|i-j|^2)\), giving the bound after integration.

For \(i=j\), the same argument bounds the second
contribution by \(O(h^2)\) and the first integrand
is \(\sin v\cot(v/(2k))/(2k)=1+O(v^2)\).
The proof also gives the same estimate, with an enlarged
\(C_0\) if necessary, for the average of the two endpoint
values instead of the integral average.

\begin{lemma}\label{lem:omega-round}
For arbitrary real \(c_1,\ldots,c_k\), put
\(I_i=[(i-1)\pi/k,i\pi/k]\).
There are two lists \(P,Q\) in \([0,1]\) of the same
length at most \(k+C\sum_i|c_i|\) such that for every
real polynomial \(f\) of degree at most \(k\),
\[
   \sum_{p\in P} f(p)-\sum_{q\in Q} f(q)
       =\sum_{i=1}^k c_i\int_{I_i}
                  \frac{d}{d\theta} f(z(\theta))\,d\theta .
\]
\end{lemma}

\begin{proof}
Set \(g(\theta)=\frac{d}{d\theta}f(z(\theta))\).
As \(f\) varies, these derivatives comprise \(\mathcal S_k\).
By cardinal interpolation the right hand side is
\[
              \frac2k\sum_i b_i g(\theta_i),
        \qquad b_i=\frac\pi2\sum_j c_j A_{ij}(\pi/2).
\]
Hence \(\sum_i|b_i|\le C_1\sum_i|c_i|\) by
\eqref{eq:omega-angular} and summability of the columns.
Let \(D_{ij}=C_0/(1+|i-j|)^2\) and take an absolute
\(0<\epsilon<1\) so small that \(\epsilon^2D\)
has maximum column sum at most \(1/2\).
Set, with absolute value taken coordinatewise,
\[
           B=(I-\epsilon^2D)^{-1}|b|,\qquad
           n_i=\max\{1,\lceil B_i/\epsilon\rceil\}.
\]

The Neumann series gives \(B\ge0\) and
\(\|B\|_1\le2\|b\|_1\). On the box
\(|u_i|\le B_i\) consider
\[
   \mathcal T_i(u)=b_i-
       \sum_j \big(A_{ij}(|u_j|/n_j)
                         -\mathbf1_{\{i=j\}}\big)u_j .
\]
Every half-width \(|u_j|/n_j\le\epsilon\).
By \eqref{eq:omega-angular},
\(|\mathcal T(u)|\le |b|+\epsilon^2DB=B\).
Moreover the derivative in \(u_j\) of
\(u_j A_{ij}(|u_j|/n_j)\) is the average of the
two endpoint values at this half-width, by the
fundamental theorem of calculus, also at zero by
continuity. Thus the derivative of \(\mathcal T\)
is bounded entrywise in modulus by \(\epsilon^2 D\).
The map is a contraction in \(\ell^1\). Let \(u\)
be its fixed point and put \(h_j=u_j/n_j\) with its sign.

Taking \(n_j\) copies of \(z(\theta_j+h_j/k)\)
in \(P\) and \(n_j\) copies of \(z(\theta_j-h_j/k)\)
in \(Q\) gives the difference
\[
 \sum_j n_j\int_{\theta_j-h_j/k}^{\theta_j+h_j/k} g(\theta)\,d\theta
       =\frac2k\sum_i g(\theta_i)
                   \sum_j A_{ij}(|h_j|)u_j
       =\frac2k\sum_i b_i g(\theta_i).
\]
These angles are in \([0,\pi]\) and the length of
either list is at most \(k+\|B\|_1/\epsilon\), as desired.
\end{proof}

\subsection{Rounding extrapolation at the Chebyshev extrema}
For \(u>0\) let \(a=(1+\cosh(u/k))/2\) and \(t=u/k\).
Write \(X_i=z(i\pi/k)\) for \(0\le i\le k\).

Lagrange interpolation at the \(X_i\)'s gives
\[
   f(a)=\sum_{i=0}^k(-1)^i\lambda_i f(X_i),\qquad
   \lambda_i=
       \frac{\gamma_i\sinh t\,\sinh u}
               {k(\cosh t-\cos(i\pi/k))},
\]
where \(\gamma_0=\gamma_k=1/2\) and all the other
\(\gamma_i=1\). Indeed in the variable \(x=2z-1\)
the nodal polynomial can be taken to be
\((x^2-1)T_k'(x)\), whose value at \(\cosh t\)
is \(k\sinh t\,\sinh u\) and whose derivative at
\(\cos(i\pi/k)\) is \((-1)^i k^2/\gamma_i\).
For the interior nodes this follows by differentiating
in the angular variable; at the two endpoints use
\(T'_k(1)=k^2,\ T'_k(-1)=(-1)^{k-1}k^2\).

For \(1\le i\le k\) put
\(w_i=\sum_{j=i}^k(-1)^{j-i}\lambda_j\).
Since \(\lambda_1,\ldots,\lambda_k\) decrease,
\(0\le w_i\le\lambda_i\). Applying interpolation to
the constant function and using summation by parts gives
\begin{equation}\label{eq:omega-tail}
 f(a)-f(1)=\sum_{i=1}^k(-1)^i w_i
                              (f(X_i)-f(X_{i-1})).
\end{equation}
In particular, applying this to \(T_k(2z-1)\) gives
\[
                   \sum_i w_i=(\cosh u-1)/2.
\]

The total fractional remainder satisfies
\[
            \sum_i(w_i-\lfloor w_i\rfloor)
              \le C\min\{k,\sqrt{u e^u}\}
                       \qquad(u\ge1).
\]

Indeed the bound by \(k\) is immediate and suffices
when \(t>1\), since \(k<u\) then. When \(t\le1\)
we have \(\lambda_i\le C u e^u/i^2\) for \(i\ge1\)
by \(1-\cos(i\pi/k)\ge2i^2/k^2\).
Sum \(\min(1,C u e^u/i^2)\) by splitting at
\(\sqrt{u e^u}\).

On the right of \eqref{eq:omega-tail} use
\(\lfloor w_i\rfloor\) copies of each oriented
endpoint difference for the integral part. Apply
Lemma~\ref{lem:omega-round} to
\(c_i=(-1)^i(w_i-\lfloor w_i\rfloor)\) for the remainder.
This writes the right side as a difference of sums
over equal length lists in \([0,1]\). Rearranging
\eqref{eq:omega-tail} gives two lists with maxima
\(a\) and one and equal power sums through order \(k\).
Their common length is at most
\begin{equation}\label{eq:omega-length}
     k+1+\frac{\cosh u-1}{2}
                          +C_2\min\{k,\sqrt{u e^u}\}
                   \qquad(u\ge1).
\end{equation}
All final multiplicities are integers.

\begin{proof}[Conclusion of Theorem~\ref{th:omega-endpoint}]
For sufficiently large \(s\) choose \(u\) by
\[
       \cosh u=2s-C_3\min\{k,\sqrt{s\log(2s)}\}
\]
for a sufficiently large absolute \(C_3\).
Then \(u\ge1\), \(u\le\log(4s)\) and \(e^u\le4s\).
Thus \eqref{eq:omega-length} is at most \(k+s\).
Add zero entries to attain exactly this length. This
gives the claimed lower half, while bounded \(s\)
are covered by increasing the absolute constant.

For \(s=1\), the two degree \(k+1\) polynomials
\(T_{k+1}(2z-1)\pm1\) have identical coefficients
except at degree zero. All roots lie in \([0,1]\),
with interior extrema counted twice by the cosine
identity. The larger maximum is one and the other
\((1+\cos(\pi/(k+1)))/2\), as in the construction
of Anari, Oveis Gharan, Saberi and Srivastava.
Thus \(F(k+1,k)\ge 1+c/k^2\), which also holds at all
positive slack by padding. This proves the asserted
comparability for bounded \(s\).
Finally \(\operatorname{arcosh} z=\log(2z)+O(z^{-2})\)
as \(z\to\infty\), yielding \eqref{eq:omega-sharp}.
\end{proof}

\section{An exact finite formula and the support of every optimizer}
\label{sec:omega-exact}

Write \(n=k+s>k\ge1\). For a vector
\(h=(h_0,\ldots,h_k)\) of strictly positive real numbers,
define \(x_0=1,\ x_{k+1}=0\) and consider the system
\begin{equation}\label{eq:omega-height}
  \sum_{i=0}^k (-1)^i h_i
           \int_{x_{i+1}}^{x_i} z^j\,dz=0
               \qquad (0\le j<k),\qquad
                  1>x_1>\dots>x_k>0 .
\end{equation}
We denote the solution by \(x(h)\) and call the \(h_i\)
\emph{heights}.

\begin{theorem}\label{th:omega-exact}
For each such \(h\) there is exactly one solution.
With \(\mathbb N_+\) denoting the positive integers,
\[
       F(k+s,k)=
        \max_{\substack{h\in\mathbb N_+^{k+1},\ h_0=1\\
                                      \sum_i h_i=k+s}}
                  \frac1{x_1(h)} .
\]
Every maximizing pair of lists, up to scaling and
reordering within lists, arises in this formula.
The signed list difference has weights
\[
       h_0,\quad (-1)^i(h_{i-1}+h_i)\ (1\le i\le k),
                        \quad (-1)^{k+1}h_k
\]
on \(x_0,\ldots,x_{k+1}\), respectively.
In particular the two lists have disjoint supports.
There are \(\binom{n-2}{k-1}\) systems in the maximum.
\end{theorem}

\begin{proof}
\emph{Existence and uniqueness for positive real heights.}
For all heights equal to one the solution is
\[
                x_i=\frac{1+\cos(i\pi/(k+1))}{2}.
\]
Indeed after writing \(z=(1+\cos\theta)/2\) one integrates
\(\operatorname{sign}(\sin((k+1)\theta))\) against a
linear combination of \(\sin(j\theta)\) for
\(1\le j\le k\). Each integral on \([0,\pi]\) is
zero by odd reflection to \([-\pi,\pi]\) and period
\(2\pi/(k+1)\) of the sign function.
If two solutions existed for unit heights, form monic polynomials
\(p,q\) of degree \(k\) with the respective interior
points as roots. The two signed height functions
on \([0,1]\) are \(\operatorname{sign}p\) and
\(\operatorname{sign}q\). By \eqref{eq:omega-height},
\[
       \int_0^1(p-q)(\operatorname{sign}p-\operatorname{sign}q)=0 .
\]
The integrand is nonnegative, and different root sets
would give strict positivity on an open interval.

At any solution with arbitrary positive heights the
Jacobian in \(x_1,\ldots,x_k\) has column \(i\)
equal to
\[
             (-1)^i(h_{i-1}+h_i)(x_i^j)_{j=0}^{k-1}.
\]
Hence it is invertible. Over a compact subset of
positive height vectors the solutions stay uniformly
away from the boundary of the ordered simplex.
Otherwise a limiting solution in the closed simplex
would have a nonzero step function with at most \(k\)
nonempty intervals, contradicting the sign-change
argument since its first \(k\) integrals still vanish.
Thus each fiber of solutions is finite, and its size
is locally constant by the implicit function theorem
and compactness. Since the positive cone is connected,
this proves existence and uniqueness throughout it.

\emph{Strict monotonicity.}
Let \(L_1(z)\) be the polynomial of degree at most
\(k-1\) taking value one at \(x_1\) and zero at all
other interior points. Differentiating
\eqref{eq:omega-height} and contracting with the
current coefficients of \(L_1\) gives
\[
    (h_0+h_1)\frac{\partial x_1}{\partial h_i}
               =(-1)^i\int_{x_{i+1}}^{x_i}L_1(z)\,dz .
\]

The right side is strictly positive at \(i=0\) and
strictly negative for \(1\le i\le k\) since
\(L_1(z)=\prod_{j=2}^k (z-x_j)/(x_1-x_j)\).

\emph{Reduction of an optimizer.}
Choose an optimizing pair with larger maximum one and
smaller maximum \(b<1\), using the strict inequality
\(F(n,k)>1\), which follows by padding from the example
\(s=1\) at the end of Section~\ref{sec:omega-endpoint}. Cancel common entries.
Neither list can vanish and the first maximum remains
one. If the second maximum decreased, padding both
reduced lists with zeros would contradict optimality.
Hence \(b\) remains present. Write the resulting signed
difference as masses \(c_i\ne0\) on distinct decreasing
nodes \(z_0=1,z_1,\ldots,z_{m-1}\).
The equations \(\sum_i c_i z_i^j=0\) for \(0\le j\le k\)
give \(m\ge k+2\) by Vandermonde invertibility.

There can be at most \(k-1\) nodes outside
\(\{0,b,1\}\). Otherwise leave \(b\) fixed, increase the
largest node slightly, and adjust \(k\) of those other
nodes to keep the positive-order equations valid.
This is possible by the implicit function theorem since
the Jacobian has columns \(c_i(j z_i^{j-1})_{j=1}^k\).
Small adjustments preserve ordering, nonnegativity,
and both original sign classes. The common size
equation does not depend on the nodes. Padding again
would contradict optimality.
Therefore \(m=k+2\), and \(0,b,1\) are all present.

Between the \(k+2\) nodes the cumulative signed count
function has at most \(k+1\) intervals, and it must
have at least \(k+1\) sign blocks. Its values on
successive intervals from the top are therefore
\((-1)^i h_i\) with \(h_i\) positive integers.
In particular the second node has negative mass and
must be \(b\). The jumps give the weights in the
statement, the common list size is \(\sum_i h_i\),
and the moment equations become \eqref{eq:omega-height}.

Conversely every positive integer height vector with
\(\sum_i h_i\le n\) produces a feasible pair by the
same jump formula and zero padding.
By strict monotonicity an optimum cannot leave any
unused size: adding one to \(h_1\) strictly decreases
\(x_1\). Nor can it have \(h_0>1\), since moving one
unit from \(h_0\) to \(h_1\) also strictly decreases
\(x_1\). Thus no cancellation occurred, and the number
of admissible vectors follows by counting compositions
of \(n-1\) into \(k\) positive parts.
\end{proof}

For example the case \(s=1\) has only the all-ones
height vector, hence the exact result
\[
                   F(k+1,k)=\sec^2(\pi/(2k+2)).
\]
For \(k=1\) the formula gives \(F(n,1)=n\).
For any fixed \(s\), the count of systems is polynomial
in \(k\). This enumeration statement alone gives no
polynomial bit complexity bound on solving or comparing
the corresponding real algebraic systems.

\section{A limiting constant at each fixed slack}
\label{sec:omega-fixed}
Write \(N=k+1\) in this section. Fix a positive
integer \(s\). We show that only a bounded number of
the first height positions matter, uniformly as \(k\)
increases. This also gives a limiting constant in the
range where the large-slack formula is not asymptotic.

\begin{theorem}\label{th:omega-fixed}
There is an integer \(J_s\) such that every maximizing
integer height vector of Theorem~\ref{th:omega-exact}
has \(h_i=1\) for \(i>J_s\). Moreover,
\[
           \lim_{k\to\infty} k^2(F(k+s,k)-1)=c_s
                        \in(0,\infty).
\]
The constant is determined by the finite set of possible
height patterns in the first \(J_s\) positions and the
limiting system \eqref{eq:omega-limit-ode} below.
In particular \(c_1=\pi^2/4\), and
\(4c_s=\log^2(4s)+O(\log(2s)\sqrt{\log(2s)/s})\)
as \(s\to\infty\).
\end{theorem}

\subsection{Uniform control of the angle polynomial}
We allow real heights \(h_i\ge1\) with \(h_0=1\)
and \(\sum_{i=1}^{N-1}(h_i-1)\le s-1\).
Write the solution nodes in the variable \(x=2z-1\)
as \(x_j=\cos\theta_j\), so
\(0=\theta_0<\cdots<\theta_N=\pi\).
Put
\[
     p(x)=2^{N-1}\prod_{j=1}^{N-1}(x-x_j),\qquad
     S(\theta)=\sin\theta\,p(\cos\theta)
            =\sin(N\theta)+\sum_{j=1}^{N-1} b_j\sin(j\theta).
\]

On \(I_i=(\theta_i,\theta_{i+1})\) write \(H=(-1)^ih_i\).
It is orthogonal to the sines through frequency \(N-1\)
by \eqref{eq:omega-height}. We prove uniformly in
the permitted heights
\begin{equation}\label{eq:omega-profilebounds}
      \|S\|_\infty\le C_s,\qquad
             c'_s/N\le |I_i|\le C_s/N ,
\end{equation}
where constants in this section may depend on \(s\).

Extend \(H\) oddly and periodically. Its convolution
with the mass-one Fejér kernel of degree \(N-1\)
vanishes. The kernel
\[
      \frac{1}{2\pi N}
          \left(\frac{\sin(N\theta/2)}{\sin(\theta/2)}\right)^2
\]
has total mass at distances greater than \(l/2\) from
zero at most \(C/(Nl)\), by direct integration of the
bound \(C/(N\theta^2)\) on \([-\pi,\pi]\).
At the center of any \(I_i\) of length \(l\), the
constant sign and magnitude at least one on that
interval, against \(|H|\le s\) elsewhere, therefore
give \(l\le C_s/N\).

Since \(\operatorname{sign}H=\operatorname{sign}S\)
on \((0,\pi)\) away from the nodes,
\begin{equation}\label{eq:omega-As}
     2\le \int_0^\pi |S|
       \le A:=\int_0^\pi |H S|
       =\int_0^\pi H\sin(N\theta)\,d\theta
       \le 2+C_s/N .
\end{equation}
The last step uses \(\sum_i(h_i-1)|I_i|\le C_s/N\);
the first uses the orthogonality of
\(\operatorname{sign}\sin(N\theta)\) to lower sines.
Thus the integral of \(|S|\) where \(S\) and
\(\sin(N\theta)\) have opposite signs is \(O_s(1/N)\).

Put \(M=\|S\|_\infty\). We have
\(\|S^{(l)}\|_\infty\le C_l N^l M\) for \(l=1,2\).
Indeed multiply the Laurent polynomial for \(S\)
by \(z^N\), obtaining an ordinary polynomial of
degree at most \(2N\) bounded by \(M\) on the unit
circle. Applying the maximum modulus principle inside,
and to the reciprocal polynomial outside, bounds it
by \(e^2M\) within distance \(1/N\) of the unit circle.
Cauchy's derivative estimates and the product rule
give the assertion.

At the grid point \(j\pi/N\), \(1\le j<N\), let
\(a_j=|S(j\pi/N)|\). On one side the reference sine
has opposite sign to that value. On that side an
interval of length \(c a_j/(NM)\) retains the sign
of \(S\) and magnitude at least \(a_j/2\), by the
derivative bound. Take \(c\) small enough for disjointness.
The preceding integral estimate gives
\(\sum_j a_j^2\le C_s M\).
Discrete sine orthogonality now gives
\[
       (M-1)^2\le (N-1)\sum_{j=1}^{N-1} b_j^2
                  \le 2\sum_{j=1}^{N-1}a_j^2
                  \le C_s M ,
\]
whenever \(M\ge1\). If \(M<1\) the desired bound is immediate.

For the opposite spacing estimate put \(R(x)=(x^2-1)p(x)\).
Let \(d_j\) denote the signed jump weights in
Theorem~\ref{th:omega-exact}, including the endpoints.
All moments of these weights through degree \(N-1\)
are zero. The usual leading-coefficient formula in
Lagrange interpolation and Vandermonde rank give
\(d_j=C/R'(x_j)\) for a common constant.

Computing the first nonzero moment gives
\[
              C=2^{N-1}\sum_{j=0}^N d_j x_j^N
               = N\int_0^\pi H(\theta)S(\theta)\,d\theta=NA .
\]
Here one integrates against the cumulative signed count,
and terms below degree \(N-1\) in \(p\) integrate to
zero. At the interior nodes \(R'(x_j)=S'(\theta_j)\),
and at the endpoints \(R'(x_j)=2S'(\theta_j)\).
Thus \(|S'(\theta_j)|\ge c'_s N\) at every node.
The second derivative bound and Rolle's theorem now
give the lower spacing in \eqref{eq:omega-profilebounds}.

\subsection{Variation of the first angle}
The polynomial cardinal at interior node \(j\), in the
new variable, is \(p(x)/((x-x_j)p'(x_j))\).
Substituting it in the derivative calculation for
\eqref{eq:omega-height} gives
\begin{equation}\label{eq:omega-anglevariation}
  \frac{\partial (N\theta_j)}{\partial h_i}
     =(-1)^{i+1}\frac{\sin\theta_j}{A}
            \int_{I_i}\frac{S(\theta)}
                           {\cos\theta-\cos\theta_j}\,d\theta ,
                 \qquad 1\le i,j<N .
\end{equation}
At a coinciding endpoint the integrand has a removable
singularity. Indeed in the \(x\)-coordinate
\(d_j\,\partial x_j/\partial h_i\) is minus
\((-1)^i\) times the integral of the cardinal on
\((x_{i+1},x_i)\), and
\(d_j p'(x_j)=-NA/\sin^2\theta_j\).

For \(j=1\) all derivatives in
\eqref{eq:omega-anglevariation} are positive. We claim
\begin{equation}\label{eq:omega-angle1}
    \frac{\partial(N\theta_1)}{\partial h_1}\ge c'_s,\qquad
    \frac{\partial(N\theta_1)}{\partial h_i}\le C_s/i^2
                                        \quad(i\ge2).
\end{equation}
For the first inequality the derivative estimates at
the left endpoint of \(I_1\) imply \(|S|\ge c'_s\)
on a subinterval of length \(c'_s/N\). The denominator
is \(O_s(N^{-2})\), and \(\sin\theta_1\asymp_s 1/N\).
For the second, the sine difference formula and the
spacing bounds give
\(\cos\theta_1-\cos\theta\ge c'_s i^2/N^2\)
on \(I_i\) for \(i\ge2\), and we use the upper bounds
on \(S\) and the interval length.
These estimates hold for all sufficiently large \(N\)
depending only on \(s\).

Choose \(J_s\) large enough that the second bound is
smaller than the first for \(i>J_s\), enlarging it to
include all smaller orders just excluded. Moving a unit
from such an \(h_i>1\) to \(h_1\) strictly increases
\(\theta_1\), by integrating the inequalities along the
line segment of height vectors. Since the objective is
\(\sec^2(\theta_1/2)\), this is impossible at a maximum.
Thus there are only finitely many candidate patterns,
independently of \(N\), with all unused positions
filled by ones.

\subsection{Passage to the limiting system}
Fix one such pattern, set \(J=J_s\),
and interpolate its heights as
\(h_i(\tau)=1+\tau c_i\), \(0\le\tau\le1\),
where \(c_i\) are fixed nonnegative integers for
\(1\le i\le J\) and zero elsewhere.
Write \(u_j^{(N)}(\tau)=N\theta_j(\tau)\).
Uniformly for \(1\le j<N\) we have
\begin{equation}\label{eq:omega-roots}
          \left|\frac{d u_j^{(N)}}{d\tau}\right|\le C_s/j,
          \qquad |u_j^{(N)}-j\pi|\le C_s/j .
\end{equation}

Indeed for \(j>2J+2\) each denominator in
\eqref{eq:omega-anglevariation} has modulus at least
\(c'_s j^2/N^2\) on intervals with \(c_i\ne0\), and
\(\sin\theta_j\le C_s j/N\). For the bounded indices,
use \(|S(\theta)|\le C_s N|\theta-\theta_j|\)
to cancel a possible small factor in the denominator.
The second estimate follows by integration from \(\tau=0\).

Pass to a subsequence with uniform convergence in \(\tau\)
for each fixed \(j\), by compactness and diagonal selection.
Denote the limiting sequence by \(u_j(\tau)\), using
\(u_0=0\). The roots are separated and positive for
\(j\ge1\). The limiting entire function, with removable
values understood, is
\[
       S_{\boldsymbol u}(x)=
              \sin x\prod_{j\ge1}
                       \frac{u_j^2-x^2}{j^2\pi^2-x^2}.
\]
In fact \(S(x/N)\to S_{\boldsymbol u}(x)\) uniformly
on every compact complex set and uniformly in \(\tau\).
To see this, divide the defining product by its value
at the all-ones heights, obtaining the identity
\[
 S(x/N)=\sin x\,\prod_{j=1}^{N-1}
   \frac{\cos(x/N)-\cos(u_j^{(N)}/N)}
        {\cos(x/N)-\cos(j\pi/N)} .
\]
For bounded complex \(x\) and sufficiently large \(j\)
each denominator is bounded below in modulus by
\(c j^2/N^2\) by \(1-\cos(j\pi/N)\ge2j^2/N^2\).
The change in the cosine from moving its node is
\(O_s(N^{-2})\) by \eqref{eq:omega-roots}.
Thus the factors are \(1+O_s(j^{-2})\). The finite
initial products converge by Taylor expansion away
from the original grid. Near it one uses continuity
after cancellation or the maximum modulus principle
on a larger circle avoiding that grid.

It follows from \eqref{eq:omega-anglevariation},
in the variable \(x=N\theta\), that
\begin{equation}\label{eq:omega-limit-ode}
 \frac{du_j}{d\tau}=
   \sum_{i=1}^{J}(-1)^{i+1}c_i u_j
      \int_{u_i}^{u_{i+1}}
          \frac{S_{\boldsymbol u}(x)}{u_j^2-x^2}\,dx,
                  \qquad u_j(0)=j\pi \quad(j\ge1).
\end{equation}
Indeed \(A\to2\) by \eqref{eq:omega-As},
\(N\sin\theta_j\to u_j\), and
\(N^2(\cos(x/N)-\cos\theta_j)\to(u_j^2-x^2)/2\).
For fixed \(j\), divide the preceding product by this
scaled cosine difference, cancelling the \(j\)-th
numerator. The same compact convergence proof gives
uniform convergence even through the removable points.
This proves the displayed system by passing to the
integrated equations.

For completeness, the system has at most one solution
with \(u_j-j\pi=O(1/j)\) uniformly on this time interval.
For two such candidate solutions write
\[
           D(\tau)=\sup_{j\ge1} j|u_j(\tau)-v_j(\tau)|.
\]
On any fixed compact real interval the difference of
the two entire functions is bounded by \(C D(\tau)\).
Indeed on a larger circle avoiding the grid the
difference of corresponding product factors is
\(O(D(\tau)/j^2)\) in the tail, and both products
are bounded there by the convergent product of
\(1+O(j^{-2})\) times a bounded finite part. Telescope
the difference and apply the maximum modulus principle.

For the integrands
\(u_j S_{\boldsymbol u}(x)/(u_j^2-x^2)\) on a fixed
interval containing all integration ranges, the same
argument with one numerator removed gives a uniform
bound and a difference bound \(C D(\tau)\) for bounded
indices \(j\).

For large \(j\), \(u_j,v_j\asymp j\) dominate the fixed
interval, so the bounds improve to \(C/j\) and
\(C D(\tau)/j\), respectively, by the ordinary
difference rule. The limits of integration differ by
at most \(D(\tau)\). Comparing the integrated equations,
multiplying by \(j\) and taking the supremum yields
\[
                     D(\tau)\le C\int_0^\tau D(v)\,dv .
\]
This bounded measurable function vanishes by Gronwall's
inequality. Thus all subsequence limits agree.

\begin{proof}[Conclusion of Theorem~\ref{th:omega-fixed}]
For each pattern the full sequence of first scaled
angles converges to \(u_1(1)\) in \eqref{eq:omega-limit-ode}.
Taking the maximum over the finitely many patterns gives
\[
       c_s=\frac14\max_{\substack{c_i\in\mathbb Z_{\ge0}\\
                             \sum_{i=1}^{J_s} c_i=s-1}}
                                 u_1(1)^2 ,
\]
since \(F-1\) at the corresponding pair is
\(\tan^2(\theta_1/2)\) and \(N=k+1\).
Positivity and finiteness follow from the spacing bounds.
At slack one use the exact formula. For the asymptotic
as \(s\to\infty\), take \(k\to\infty\) at each such
\(s\) in \eqref{eq:omega-sharp}, whose constant is
absolute, and note that
\(k\operatorname{arcosh}(2F-1)\to2\sqrt{c_s}\).
\end{proof}

\section{Curvature in all height coordinates}
\label{sec:omega-curvature}

There is a useful exact strict concavity in the continuous
optimization behind the integer problem. Use
\(h_0=1,\ h=(h_1,\ldots,h_k)>0\), now allowing real
coordinates. Normalize the second-largest location to one
and let the top point be \(a=a(h)>1\), with the remaining
nodes \(1=z_0>z_1>\cdots>z_k=0\). Thus
\(a=1/x_1(h)\) in Theorem~\ref{th:omega-exact}, and
\[
         f(a)=\sum_{i=0}^k(-1)^i m_i f(z_i),
      \qquad m_i=h_i+h_{i+1},\quad h_{k+1}=0
\]
for every polynomial \(f\) of degree at most \(k\).
The functions \(a,z_i\) are smooth by the implicit
function theorem. In the remainder of this section
assume \(k\ge2\), and write
\(p(x)=\prod_{i=1}^{k-1}(x-z_i)\) for the monic polynomial
vanishing at the interior nodes.

\begin{theorem}\label{th:omega-negative}
Along any affine line \(h+t v\) in the positive cone,
using dots for differentiation at the current point,
\[
    -\ddot a=
       \sum_{i=1}^{k-1}
          \frac{1}{a-z_i}\left[
                \dot a^2+
             \frac{a(a-1)\dot z_i^2}{z_i(1-z_i)}\right] .
\]
In particular \(a\) has negative definite Hessian
at every point.
\end{theorem}

\begin{proof}
Freeze the polynomial \(p\)
at the current node locations and use a primitive of
\(p\) for \(f\). Differentiate the displayed identity
twice with this fixed test. The terms involving first
derivatives of the multiplicities disappear since the
endpoints are fixed and \(p\) vanishes at all interior
nodes. The second derivatives of the multiplicities
vanish by affinity. Thus

\[
      p(a)\ddot a+p'(a)\dot a^2
             =\sum_{i=1}^{k-1}(-1)^i m_i p'(z_i)\dot z_i^2.
\]
Lagrange interpolation gives
\[
      (-1)^i m_i=\frac{a(a-1)p(a)}
               {(a-z_i)z_i(z_i-1)p'(z_i)}
                        \qquad(1\le i<k).
\]
Substitution proves the formula. If all terms on its
right vanish, \(\dot a\) and all \(\dot z_i\) vanish.
Differentiating the original identity once for arbitrary
test polynomials gives vanishing of all \(\dot m_i\)
by invertibility of the Vandermonde matrix. This forces
\(v=0\).
\end{proof}

Here are two implications for a putative tie. With fixed
integer total, all optimizing height vectors are vertices
of a polytope containing no other integer point, including
on its boundary. In particular the differences of any
two distinct optimizers have relatively prime coordinates
and the total number of optimizers is at most
\(2^{k-1}\): distinct maximizers must have different
residue vectors modulo two and the sum fixes their parity.
Indeed any nontrivial convex combination of maximizers
would have strictly larger value.

More quantitatively, for a nonzero integer displacement
\(v\) preserving total mass and an exact tie at both
ends of the segment from \(h\) to \(h+v\), the
polynomial formula for the first derivative gives
\[
   \dot a(0)=\sum_{i=1}^k v_i
        \int_{z_i}^{z_{i-1}}\frac{|p(x)|}{p(a)}\,dx
             =\int_0^1(1-t)(-\ddot a(t))\,dt>0 .
\]
Here \(p,a,z_i\) in the middle expression are evaluated
at \(h\). At the other endpoint the derivative is
negative. These conditions do not by themselves exclude
ties, since the intervening height vectors need not be
integral.

\subsection{Strict mixed derivatives and their order}
There is a further formula showing that every pair of
different heights has a positive mixed derivative.
Write \(a_i=\partial a/\partial h_i\),
\(a_{ij}=\partial^2a/(\partial h_i\partial h_j)\),
\(A=a(a-1)\), \(D(x)=x(1-x)(a-x)\), and
\(I_i=(z_i,z_{i-1})\), \(1\le i\le k\).
On \(I_i\) use probability density
\(|p(x)|/(a_i p(a))\). This is normalized by the
first derivative formula and \(a_i>0\).

\begin{theorem}\label{th:omega-mixed}
For \(i\ne j\), with independent coordinates \(x,y\)
from the indicated intervals, one has
\[
     W_{ij}:=\frac{A a_{ij}}{a_i a_j}
          =\mathbb E_{I_i,I_j}
            \left[2a-x-y+\frac{D(x)+D(y)}{(x-y)^2}\right]>0.
\]
For \(i<j<l\),
\(W_{il}<\min(W_{ij},W_{jl})\).
For \(i<j<l<m\),
\(W_{il}+W_{jm}<W_{im}+W_{jl}\).
\end{theorem}

\begin{proof}
For \(1\le b<k\) choose the test polynomial with
\(f'(x)=(x-a)p(x)/(x-z_b)\), with the nodes fixed
when differentiating. The only node where \(f'\)
does not vanish among the moving ones is \(z_b\).
Using
\((-1)^b m_b f'(z_b)=A p(a)/(z_b(1-z_b))\)
gives
\[
       \frac{\partial z_b}{\partial h_i}
          =\frac{z_b(1-z_b)a_i}{A}\,
                \mathbb E_{I_i}\frac{a-x}{x-z_b}.
\]

Polarizing Theorem~\ref{th:omega-negative} and inserting
these derivatives gives \(-W_{ij}\) as the expectation
of
\[
          \sum_{b=1}^{k-1}
             \frac{A+z_b(1-z_b)(a-x)(a-y)/
                          ((x-z_b)(y-z_b))}{a-z_b}.
\]
To keep track
of the terms, put \(B(x)=x(1-x)\). Expanding
\((a-x)/(x-z_b)=(a-z_b)/(x-z_b)-1\)
instead gives the immediate expression
\[
    a+z_b-1-\frac{B(z_b)}{x-z_b}
             -\frac{B(z_b)}{y-z_b}
             +\frac{D(z_b)}{(x-z_b)(y-z_b)} .
\]
Using \(p'/p=\sum_b(\,\cdot\,-z_b)^{-1}\),
the sum reduces to
\[
   -B(x)\frac{p'(x)}{p(x)}
   -B(y)\frac{p'(y)}{p(y)}
   +\frac{D(x)p'(x)/p(x)-D(y)p'(y)/p(y)}{y-x}.
\]
Indeed the affine terms cancel by the identities
\[
 \frac{B(z)-B(x)}{x-z}=x+z-1,\quad
 \frac{D(z)-D(x)}{x-z}
                 =-(x^2+xz+z^2)+(a+1)(x+z)-a .
\]

For the expectation multiply by \(|p(x)p(y)|\)
and integrate by parts in each variable. The boundary
terms vanish because \(B,D\) vanish at zero and one
and \(p\) vanishes at the interior endpoints.
For adjacent intervals the possible singularity is
integrable even after differentiation: near their
common endpoint \(c\),
\(|p(x)p(y)|/(x-y)^2=O(|x-c||y-c|/(x-y)^2)=O(1)\).
Thus one may first fix the other variable in its open
interval and then integrate. The result for \(-W_{ij}\)
is the expectation of
\[
    B'(x)+B'(y)+\frac{D'(y)-D'(x)}{y-x}
                      -\frac{D(x)+D(y)}{(x-y)^2}
          =x+y-2a-\frac{D(x)+D(y)}{(x-y)^2},
\]
proving the formula.

For \(1>x>y>0\) let \(m=(x+y)/2,\ t=x-y\).
The positive kernel inside the expectation is
\[
    K(x,y)=\frac{3a-1-m}{2}+\frac{2D(m)}{t^2}.
\]
Thus
\[
   K_x=-\tfrac14+D'(m)/t^2-4D(m)/t^3,\qquad
   K_y=-\tfrac14+D'(m)/t^2+4D(m)/t^3 .
\]
Since \(D'/D=1/m-1/(1-m)-1/(a-m)\) at \(m\),
and \(t<2\min(m,1-m)\), the first is negative.
For the second,
\(D'(m)+4D(m)/t>D(m)/m=(1-m)(a-m)>t^2/4\);
hence \(K_y>0\).
Finally
\[
          K_{xy}=\frac{D''(m)t^2/2-12D(m)}{t^4}<0 .
\]
Indeed if \(D''(m)>0\), then \(m>2/3\),
\(D''(m)\le2\), and \(t^2<4(1-m)^2\).

Monotonicity in each argument gives the three-index
inequality. Integrating \(K_{xy}<0\) over a rectangle
with separated coordinate ranges and averaging over the
four independent intervals gives the four-index inequality.
\end{proof}

\begin{corollary}\label{cor:omega-convex-tie}
If two distinct optimal height vectors at \(n,k\)
have \(\ell^1\) distance \(2d\), then
\[
                 F(n-d,k)+F(n+d,k)>2F(n,k).
\]
\end{corollary}
\begin{proof}
Their coordinatewise minimum and maximum have total
list sizes \(n-d,n+d\), respectively. The two original
vectors are incomparable because they have equal totals.
Integrate \(a_{ij}>0\) over the rectangle obtained
by moving from the minimum in the two disjoint positive
directions toward these vectors. This gives strict
supermodularity, and maximization at the two other
sizes gives the inequality.
\end{proof}

For example, the inequality would prevent a tie
wherever a corresponding discrete concavity bound
holds. Such concavity cannot be asserted everywhere:
already \(F(4,2)+F(6,2)>2F(5,2)\), since solving
\eqref{eq:omega-height} for \(k=2\) gives \(F(4,2)=3/2\),
\(F(5,2)=8/5\) and \(F(6,2)=(2+\sqrt{10})/3\). The corollary is a necessary condition only.

\subsection{A strict comparison for integer exchanges}
An additional sign is needed to compare different
relative changes in the heights. Restore the top height
by homogenizing the value,
\[
             B(H)=h_0\, a(h_1/h_0,\ldots,h_k/h_0),
        \qquad H=(h_0,h_1,\ldots,h_k)>0 .
\]
Here \(h_0\) too may vary continuously.
Subscripts on \(B\) denote differentiation.

\begin{proposition}\label{prop:omega-homogeneous}
For every \(0\le i<j\le k\), \(B_{ij}(H)>0\).
In particular at every \(h>0\) one has
\(-D^2a(h)h>0\) in each coordinate.
For arbitrary vectors \(w,u\) the mixed variation is
\begin{equation}\label{eq:omega-laplacian}
     w^T D^2B(H)u
         =-\sum_{i<j} B_{ij}(H) h_i h_j
          \left(\frac{w_i}{h_i}-\frac{w_j}{h_j}\right)
          \left(\frac{u_i}{h_i}-\frac{u_j}{h_j}\right).
\end{equation}
\end{proposition}

\begin{proof}
It suffices to work at \(h_0=1\). Theorem~\ref{th:omega-mixed}
covers \(i,j>0\), so we need only show that
\(B_{0i}=-\sum_{j>0}a_{ij}h_j>0\) for \(i>0\).
In the notation of that theorem let \(K(x,y)\)
be its kernel, now evaluated at \(1<x<a\) and
\(y\in I_i\). We claim
\[
  \frac{B_{0i}}{a_i}
      =1-\frac{1}{A p(a)}
             \mathbb E_{y\in I_i}\int_1^a p(x)K(x,y)\,dx.
\]
Indeed the moment identities give, for any polynomial
\(q\) of degree at most \(k-1\),
\[
   \sum_{j>0} h_j (-1)^{j-1}\int_{I_j} q(x)\,dx
                  =\int_1^a q(x)\,dx .
\]
Use this for \(q=p\) and for \(q=(a-x)p(x)/(x-z_b)\)
for each interior node \(z_b\). Thus the polarized
formula for the direction \(h\) uses the same integrand
as the one for a single interval in
Theorem~\ref{th:omega-mixed}, with measure
\(p(x)\,dx/p(a)\) on \((1,a)\) instead.
Integrating by parts again gives \(-K\) in this
expression for \(B_{0i}\), with one boundary term.
At \(x=a\) the contribution from
\(-x(1-x)p'(x)\) is \(A p(a)\), and the
remaining term has factor \(D(a)=0\). This proves
the claim.

At the corner \(x=y=1\), the factors \(D(x),D(y)\)
are each \(O(x-y)\), so the differentiated kernel has
at most an integrable \(O(1/(x-y))\) singularity.

Since \(p(x)/x\) increases on \([1,a]\), by
\(p'/p=\sum_b(x-z_b)^{-1}\), a sufficient bound for
each \(0<y<1\) is
\[
                 \int_v^a xK(x,y)\,dx < a A
                         \qquad(1\le v\le a).
\]
Indeed, expand \(p(x)/x\) as its initial value
plus the integral of its nonnegative derivative
and change the order of integration. To prove the
bound, use the expansion
\[
 K(x,y)=a+y-1+\frac{D'(y)}{x-y}+\frac{2D(y)}{(x-y)^2}.
\]
If a maximum over \(v\) is at an interior point,
then \(K(v,y)=0\). The quadratic
\((K(x,y)-a)(x-y)^2\) is concave with positive
value at \(x=y\) and negative value at \(x=v\).
Therefore \(K(x,y)<a\) on \([v,a]\), so the
integral is bounded by \(a(a^2-1)/2<a A\).
The endpoint \(v=a\) is trivial. For \(v=1\)
the difference \(a A-\int_1^a xK(x,y)\,dx\)
is
\[
 \frac{a-1}{2}(a^2+3ay-2a-10y^2+3y+1)
       -y(-4ay+3a+5y^2-4y)\log\frac{a-y}{1-y}.
\]
With \(t=a-1,\ u=1-y\), its value and first derivative
vanish at \(t=0\), and its second derivative in \(t\) is
\[
        \frac{t(3t^2+3tu+3t+u^2+u+1)}{(t+u)^2}>0.
\]
This proves strict positivity of \(B_{0i}\).
Finally \(D^2 B(H)H=0\) by homogeneity.
Eliminating the diagonal entries gives
\eqref{eq:omega-laplacian}.
\end{proof}

\begin{theorem}\label{th:omega-exchange}
Let \(H,H'\) be two distinct maximizing height
vectors of the same size, both with zeroth entry one.
There is no decomposition \(H'-H=w+u\)
into two nonzero integer vectors of sum zero,
each with zeroth entry zero, satisfying the following
relative order condition at both \(Z=H\) and \(Z=H'\):
\[
        (w_i Z_j-w_j Z_i)(u_i Z_j-u_j Z_i)\ge0
                                  \qquad(0\le i<j\le k).
\]
The same exclusion holds if \(H'\) instead maximizes
over real heights with each entry at least one, and
then only \(w\) has to be integral.
\end{theorem}

\begin{proof}
The comparisons with index zero give \(w_i u_i\ge0\)
for all \(i\), so \(Z=H+s w+t u\), \(0\le s,t\le1\),
remains coordinatewise between \(H\) and \(H'\).
For fixed \(i,j\), the sum of the two determinants
in the hypothesis is the same at \(H,H'\) since
\(w+u=H'-H\). Thus at these two endpoints both
determinants have the weak sign of this sum, and
both vanish if it is zero. On the parallelogram
the first determinant is affine in \(t\) alone
and the second affine in \(s\) alone. Hence their
product remains nonnegative throughout.
At every \(Z\) at least one product is positive:
the lists \(w_i/Z_i\) and \(u_i/Z_i\) are both
nonconstant since their zeroth entries vanish,
and they admit a common weakly increasing ordering.
The extreme pair in that ordering gives strictness.
Therefore \eqref{eq:omega-laplacian} gives
\(w^T D^2 B(Z)u<0\). Integration yields
\[
                 B(H+w)+B(H'-w)>B(H)+B(H'),
\]
contradicting the assumed two optimalities.
\end{proof}

For example let two distinct integer optimizers have
\(d=\|H'-H\|_1/2>1\). For each \(i,j>0\)
with \(H'_i>H_i,\ H'_j<H_j\), at least one of
\[
     \frac{H'_i}{H_i+1}<
          \max_{\ell\notin\{i,j\}}\frac{H'_\ell}{H_\ell},
     \qquad
     \frac{H'_j+1}{H_j}>
          \min_{\ell\notin\{i,j\}}\frac{H'_\ell}{H_\ell}
\]
must hold, where the remaining indices include zero.
Indeed if both fail, the same two weak comparisons
hold with left sides \((H'_i-1)/H_i\) and
\(H'_j/(H_j-1)\), respectively. These four comparisons
give the relative order at both endpoints for
\(w=e_i-e_j\), which is excluded by the theorem.
This test permits single transfers and does not
alone decide uniqueness.

\section{Eventual uniqueness at every fixed slack}
\label{sec:omega-strip}
\begin{theorem}\label{th:omega-strip}
For every fixed positive integer \(s\), there is a
single finite sequence of excess heights, extended by
zeros, giving the unique maximizing composition for
\(F(k+s,k)\) for all sufficiently large \(k\).
Thus the optimizing lists are unique up to scaling
and permutations in this range.
\end{theorem}

We prove a stronger separation assertion. Start with
any fixed \(h_0=1,\ h_i>0\) for \(i\ge1\), with
\(h_i=1\) for \(i>J\) where \(J\) is fixed. Truncate
to indices \(0,\ldots,N-1\), where \(N=k+1>J+1\).
In the notation of Theorem~\ref{th:omega-fixed}, write
\[
           b_N(h)=N\theta_1,\qquad
           a_N(h)=\sec^2\big(b_N(h)/(2N)\big).
\]
We will show that \(b_N(h)\) has an asymptotic expansion
to all orders in \((2\pi N)^{-2}\), and that the
coefficients determine every \(h_i\). In particular
two different fixed profiles have a strict eventual
ordering. This proves Theorem~\ref{th:omega-strip} by
Theorem~\ref{th:omega-fixed}, which reduces the maximum
at fixed \(s\) to finitely many such profiles.

\subsection{A strip with finitely many changed cells}
Let
\[
  \mathcal S_N=\{z:0<\operatorname{Re} z<N\pi,\
                         \operatorname{Im} z>0\},
       \qquad x=\cos(z/N).
\]
This gives a conformal map to the lower half-plane.
Put \(x_j=\cos\theta_j\), \(0\le j\le N\), and
let \(d_j\) be the signed jump weights on these
nodes. The same definitions work with positive real
heights. With arguments between \(-\pi\) and zero,
consider
\[
       \Phi_{h,N}(z)=\sum_{j=0}^N d_j\log(x-x_j).
\]
The vanishing moments through order \(N-1\) imply
\[
  \frac{d\Phi_{h,N}}{dx}=\frac{C}{\prod_{j=0}^N(x-x_j)},
     \qquad \Phi_{h,N}=C' x^{-N}+O(x^{-N-1})
                              \quad (x\to\infty),
\]
with nonzero real \(C,C'\). In fact the vanishing
makes the numerator constant and the residues are
nonzero. The imaginary part on the real boundary arc
from \(N\theta_i\) to \(N\theta_{i+1}\) is
\(\sigma_i\pi h_i\), where \(\sigma_i=(-1)^{i+1}\).

The zero set of the imaginary part within the
half-strip consists of \(N-1\) simple arcs from the
interior boundary knots to infinity, one per knot.
To see this, work in the lower half \(x\)-plane.
The derivative never vanishes, and the real part
is strictly monotone along each zero arc. At each
interior knot there is exactly one incident arc
by the logarithmic expansion, since the boundary
imaginary parts have opposite signs. At each extreme
knot the single incident arc lies on the exterior
real ray. Near infinity there are precisely \(N-1\)
interior arcs by the leading power \(x^{-N}\).
There are no other possible ends, by local
invertibility, reflection at regular points of the
exterior real rays and the nonzero boundary values
on the other intervals. More explicitly, away from
the knots and infinity the zero set including
regular boundary rays is locally a smooth arc.
Removing small neighborhoods of the singular points
leaves a compact one-dimensional manifold with
boundary. Monotonicity excludes loops and any
connection from infinity back to itself. Thus all
\(N-1\) arcs leaving infinity must reach distinct
interior knots.

These arcs and the two extreme rays partition
\(\mathcal S_N\) into cells indexed by the real
boundary intervals. On cell \(i\), \(\Phi_{h,N}\)
is a conformal bijection onto
\[
                    0<\sigma_i\operatorname{Im} w<\pi h_i .
\]
Indeed its imaginary part has the indicated bounds
by the maximum principle, using the logarithmic
expansions at the two ends of the interval.
The map is proper into the open horizontal strip:
approaching the boundary forces the imaginary part
to its boundary values or the real part to infinity
in absolute value. A proper local homeomorphism
onto a connected simply connected strip is a
homeomorphism, using openness and closedness for
surjectivity and the covering property for injectivity.
The real boundary interval maps monotonically along
the far edge of this horizontal strip. The two
side arcs map to the two half-rays of its real edge,
meeting at zero in the limit at infinity.

For the all-ones heights \(h_i=1\), write \(\Phi_*\)
for the resulting function on \(\mathcal S_N\).
It is independent of \(N\) there:
\[
          \Phi_*(z)=2\log\frac{1-e^{iz}}{1+e^{iz}} .
\]
Indeed exponentiation gives
\((T_N(x)-1)/(T_N(x)+1)=-\tan^2(z/2)\) by the
all-ones knot formula and multiplicities, and the
logarithm vanishes at infinity. The cells are
\(i\pi<\operatorname{Re} z<(i+1)\pi\).

In each such cell postcompose \(\Phi_*\) with the
homeomorphism \(W_i\) of its horizontal image to the
one of height \(\pi h_i\). Keep the real part
unchanged and apply a fixed increasing piecewise
linear function to the absolute imaginary part,
preserving its sign and mapping \([0,\pi]\) to
\([0,\pi h_i]\). Choose this function to be the
identity near zero, and take \(W_i\) to be the
identity throughout when \(h_i=1\).
Let \(U_h\) denote this changed \(\Phi_*\), including
the common boundary values on the vertical seams.
It is independent of \(N\) and is thus defined on
the entire first quadrant. Moreover \(U_h=\Phi_*\)
there outside a fixed disk, since only finitely many
cells change and \(\Phi_*\to0\) uniformly high
in the upper half-plane.

We get an orientation-preserving homeomorphism
\(f_N:\mathcal S_N\to\mathcal S_N\) by
\[
                \Phi_{h,N}(f_N(z))=U_h(z)
\]
using the inverse in the corresponding cell.
On adjoining cells the half-rays agree, so the
inverses join along the shared seam. The map
extends continuously and bijectively to the
boundary including infinity, by the edge maps
and the logarithmic behavior at each knot.
In particular
\[
           f_N(0)=0,\qquad f_N(\pi)=b_N(h),\qquad
                         f_N(N\pi)=N\pi .
\]
Reflect across the real and the two vertical boundary
lines. The extension to the full plane satisfies
\[
 f_N(-z)=-f_N(z),\quad f_N(\bar z)=\overline{f_N(z)},
       \qquad f_N(z+L)=f_N(z)+L,\qquad L=2\pi N.
\]
It is conformal off disks of fixed radius \(R_0\)
centered at \(mL,\ m\in\mathbb Z\), by local inversion
where \(U_h=\Phi_*\) and Schwarz reflection.
Isolated boundary knots there are removable by
continuity. For each fixed \(N\),
\(f_N(z)-z=O_N(1)\) as \(|\operatorname{Im}z|\to\infty\).
For the imaginary parts this follows from
\(\log|\Phi_{h,N}(w)|=-\operatorname{Im}w+O_N(1)\)
high in \(\mathcal S_N\) and the same estimate for
\(\Phi_*\); the real parts are controlled by
the strip width and periodicity.

One more useful fact is that
\[
                     f_N\circ f_M^{-1}
\]
is conformal on the image under \(f_M\) of any
fixed disk centered at zero once \(M,N\) are both
large enough relative to its radius. On the
first quadrant this follows by cancelling the common
\(U_h\) and using local inversion for the two
\(\Phi\)'s, also at the seams. Reflection and
removability apply at the axes. In particular no
analyticity of the changes \(W_i\) is required.

\subsection{The normalized map for an isolated change}
Write \(P_N\) for the negative Laurent part of \(f_N\)
in the annulus \(R_0<|z|<L-R_0\), so it has expansion
\[
                 P_N(z)=\sum_{q\ge1} c_{q,N}z^{1-2q}
                               \quad (|z|>R_0).
\]
Off the disks one has the exact formula
\begin{equation}\label{eq:omega-array}
               f_N(z)=z+\sum_{m\in\mathbb Z}P_N(z-mL),
\end{equation}
with symmetric summation. For fixed \(N\), after
pairing opposite terms the series converges locally
uniformly by \(P_N(z)=c_{1,N}/z+O_N(z^{-3})\).
It is periodic by reindexing. The difference between
the two sides extends through the disk at zero by
the choice of negative part, and likewise through
all translates. It is bounded near the two ends
of a vertical period strip. For the terms with
power \(-1\), this follows by the pairing
\(2z/(z^2-m^2 L^2)\) whose absolute values for
\(m\ge1,\ |\operatorname{Re}z|\le L/2\) sum to
\(O_N(1)\) at large imaginary part, by integral
comparison. Terms of order \(-3\) are absolutely
summable there. Thus the entire difference is
constant, and zero by oddness.

We include bounds to justify expansions of any
fixed order. Choose \(R>R_0+\pi+1\) and let
\[
       D_N^2=\sum_{q\ge1}(2q-1)|c_{q,N}|^2 R^{2-4q}.
\]
For the positive Laurent coefficients \(b_{j,N}\)
of \(f_N\) at powers \(z^{2j-1}\), the nonnegative
oriented area inside \(f_N(|z|=R)\) gives
\[
       D_N^2\le\sum_{j\ge1}(2j-1)|b_{j,N}|^2 R^{4j-2}
\]
by integrating \(\overline{f_N}\,df_N/(2\mathrm i)\).
For \(|z|\ge2R\) one has
\(|P_N'(z)|\le C_R D_N/|z|^2\) by Cauchy--Schwarz.
Consequently on \(|z|\le 2R\), the sum in
\eqref{eq:omega-array} over \(m\ne0\) is
\(O_R(D_N/L^2)\), by pairing and the derivative bound.
In the weighted norm on radius \(R\) of the last display,
the Cauchy coefficients of this sum are \(O_R(D_N/L^2)\). Thus \(D_N\le R+O_R(D_N/L^2)\),
and \(D_N\) is uniformly bounded.

Along a subsequence the \(P_N\) therefore converge
uniformly on compact subsets of \(|z|>R\) to a
function \(P\), by the coefficient bounds. The
translated terms tend to zero there, so \(f_N\) converges
there to
\[
                  f(z)=z+P(z)=z+\sum_{q\ge1}c_q z^{1-2q}.
\]
The same subsequence converges locally uniformly
on the entire plane. In fact, on any large fixed
disk choose \(M\) as in the preceding subsection.
The maps \(f_N\circ f_M^{-1}\) are then holomorphic
on the image of that disk and converge uniformly
on its boundary. The maximum principle gives the
assertion. The limiting composition is conformal
by the theorem on locally uniform limits of
injective holomorphic functions, since the exterior
limit is nonconstant. This argument on arbitrarily
large disks shows that \(f\) is one-to-one on
the plane, a homeomorphism onto it by openness
and properness. It preserves the axes and quadrants
by the symmetries and the normalization at infinity.

Any two subsequential limits give an entire conformal
change of coordinates normalized by
\(z+O(1/z)\) at infinity, and so are identical.
We have proved full convergence to \(f\), as well
as conformality of \(f_N\circ f^{-1}\) on \(f\)
of each fixed disk for all sufficiently large \(N\).

\subsection{Recovering the exterior Laurent coefficients}
Put \(T=L^{-2}\) and
\(A_{j,N}=b_{j,N}-\mathbf 1_{\{j=1\}}\).
Expanding the translated terms in
\eqref{eq:omega-array} at zero yields
\begin{equation}\label{eq:omega-arrayregular}
 A_{j,N}=-2\sum_{q\ge1}
     \binom{2q+2j-3}{2j-1}\zeta(2q+2j-2)
               c_{q,N}T^{q+j-1},
\end{equation}
where the binomial coefficient in this formula
uses the expansion of
\((1-w)^{-(2q-1)}\) at order \(2j-1\).

For any fixed disk, the part at orders
\(q+j-1>r\) in the resulting positive Laurent
series is \(O_r(T^{r+1})\) there. This follows
directly from the bounded norm \(D_N\), the
bound \(2^{2q+2j}\) on the binomial coefficients
and a geometric sum. In particular \(A_{j,N}=O_j(T^j)\).

For each \(j\ge1\), let \(Q_j(w)\) be the odd monic
polynomial of degree \(2j-1\) such that
\[
 Q_j(f(z))=z^{2j-1}+\sum_{q\ge1} U_{j,q} z^{1-2q}.
\]
Successively cancelling lower positive powers constructs
it uniquely. It uses only \(c_1,\ldots,c_{j-1}\);
\(U_{j,q}\) uses only \(c_1,\ldots,c_{j+q-1}\).
These claims follow by counting the loss \(2l\)
in power each time a term \(c_l z^{1-2l}\)
is used instead of \(z\).

On each fixed disk we have, for every \(r\ge1\),
\begin{equation}\label{eq:omega-arrayinterior}
 f_N(z)=f(z)+\sum_{j=1}^r A_{j,N}Q_j(f(z))
                                      +O_r(T^{r+1}).
\end{equation}
To prove this, subtract the displayed main terms and
use the coordinate \(w=f(z)\). The difference is
holomorphic in \(w\) on the image of a larger fixed
disk. On a surrounding circle \(|z|=R'>R\) the
positive Laurent part of the difference is
\(O_r(T^{r+1})\) by \eqref{eq:omega-arrayregular}.
The negative part extends to \(|z|>R'\) vanishing
at infinity and hence, in the \(w\)-coordinate,
extends to the exterior of the image contour
with the same decay. Its Cauchy integral for
interior evaluation is zero by deforming to infinity.
The integral of the positive part is
\(O_r(T^{r+1})\) uniformly on the original disk,
as asserted.

Taking negative Laurent coefficients in
\eqref{eq:omega-arrayinterior} gives
\[
             c_{q,N}=c_q+\sum_{j=1}^r A_{j,N}U_{j,q}
                                      +O_{q,r}(T^{r+1}).
\]
Combined with \eqref{eq:omega-arrayregular}, this
proves inductively that \(c_{q,N}\) has an expansion
to every order and its coefficient at order \(l\)
uses only \(c_1,\ldots,c_{q+l-1}\) for \(l\ge1\).
In detail the zeroth term is \(c_q\). To find
the term at order \(l\) in \(A_{j,N}\) one uses
only coefficients at orders \(l-q-j+1\ge0\) of
\(c_{q,N}\), already known. For a strictly positive
such order the largest needed index is
\(q+(l-q-j+1)-1=l-j\). The zeroth-order case
uses \(c_{l-j+1}\). Thus \(A_{j,N}\) at order \(l\)
uses indices at most \(l-j+1\), and substituting
in the preceding display proves the induction.

Consequently the term at order \(r\ge1\) in
\(b_N(h)=f_N(\pi)\) is
\[
      -2(2r-1)\zeta(2r)c_r f(\pi)
                +\text{a function of } f(\pi),c_1,\ldots,c_{r-1}.
\]
Only \(j=1,\ q=r\) in \eqref{eq:omega-arrayregular}
can involve \(c_r\) at this order, and \(Q_1(w)=w\).
Since the zeroth term \(f(\pi)\) is strictly positive,
the asymptotic coefficients determine the entire
exterior Laurent series of \(f\).

\subsection{Reading the heights}
For each fixed profile the function
\[
                  \Psi_h(w)=U_h(f^{-1}(w))
\]
is holomorphic in the first quadrant. Indeed locally
there one may write it as
\(\Phi_{h,N}\circ f_N\circ f^{-1}\) for sufficiently
large \(N\), which is holomorphic by the construction.
If two profiles give the same exterior Laurent series,
their maps \(f\) coincide near infinity. The functions
\(U_h\) there agree with \(\Phi_*\), so the corresponding
\(\Psi_h\)'s agree on an open set and hence throughout
the quadrant. On the positive real axis the imaginary
part has successive constant boundary values
\(\sigma_i\pi h_i\) on the intervals from \(f(i\pi)\)
to \(f((i+1)\pi)\), with a change of sign at every
knot. Thus all the heights agree.

This proves the asserted strict eventual ordering:
different profiles have a first differing asymptotic
coefficient at finite order. For fixed \(s\) there
are only finitely many competing profiles, so the
same one wins strictly for every sufficiently large
\(N\), completing the proof of
Theorem~\ref{th:omega-strip}. The assertion does not
supply a numerical threshold in \(N\).

\section{Strict ordering of all maximizing heights}
\label{sec:omega-sorting}

\begin{theorem}\label{th:omega-sorting}
For any positive real \(h_0\), among permutations
of a fixed multiset of positive real heights
\(h_1,\ldots,h_k\), the quantity
\[
            a(h_1/h_0,\ldots,h_k/h_0)
\]
is maximized by the nonincreasing ordering and by no
other ordering. In particular
every maximizing integer composition of
Theorem~\ref{th:omega-exact} has
\(h_1\ge\cdots\ge h_k\). The number of remaining
candidates for \(F(k+s,k)\) is the number of
partitions of \(s-1\) into at most \(k\) parts.
\end{theorem}

We prove that every ordering with an inversion
admits an improving permutation. The permutation
may involve more than one pair and is not prescribed
to be an adjacent transposition. Assume \(k\ge2\).

\subsection{The influence of the first height}
Use \(B(H)=h_0a(h/h_0)\) from
Proposition~\ref{prop:omega-homogeneous}, with
\(h=(h_1,\ldots,h_k)\). We first show
\begin{equation}\label{eq:omega-influence}
             \frac{B_{0i}}{B_i}>
                   \frac{B_{0j}}{B_j}
                          \qquad(1\le i<j\le k).
\end{equation}
By homogeneity work at \(h_0=1\). In the notation of
Theorem~\ref{th:omega-mixed} the formula for \(B_{0i}\)
in Proposition~\ref{prop:omega-homogeneous} reduces
the claim to strict decrease of
\[
         \int_1^a p(x)K(x,y)\,dx
                                 \quad(0<y<1)
\]
in \(y\). Write \(t=a-1,\ v=1-y,\ u=x-1\).
Differentiating the kernel gives
\[
     (x-y)^3 K_y
       =u^3+(2-2t-3v)u^2+
                    (2tv-3t-2v)u+tv.
\]
At \(x=1\) this is positive, and at \(x=a\) it
is negative since \(K(a,y)=a-(a-1)y/(a-y)\).
The cubic has just one positive critical point
because its derivative has negative constant term.
Thus \(K_y\) changes from positive to negative
exactly once on \((1,a)\).
For \(I(a,y)=\int_1^a K(x,y)\,dx\), the expansion
of the kernel gives
\[
      I=(a-1)(a+3y-1)+
                       D'(y)\log\frac{a-y}{1-y},\qquad
      I_{yaa}=-\frac{2a(a-1)}{(a-y)^3},
\]
with \(I_y=I_{ya}=0\) at \(a=1\).
Hence \(\int_1^a K_y(x,y)\,dx<0\).
The positive increasing factor \(p(x)\) preserves
this strict inequality by comparison with its
value at the unique change of sign. This proves
\eqref{eq:omega-influence}.

\subsection{An ordered transfer from a limiting comparison}
Let \(1=z_0>z_1>\dots>z_k=0\) be the unique
knots of \eqref{eq:omega-height} for the \(k\)
heights \(h_1,\ldots,h_k\), using moment order
\(k-1\). Write \(d_i\) for their signed weights,
starting with \(d_0=h_1\), and set
\[
                     C(h)=\sum_{i=0}^k d_i z_i^k .
\]
Then \(C(h)>0\) and \(C\) is strictly increasing
in each height. For the first assertion use
\[
       \sum_i \frac{d_i}{z-z_i}
                  =\frac{C(h)}{\prod_i(z-z_i)}
\]
at the residue at one. For the second take a monic
polynomial of degree \(k\) whose derivative is
\(k\prod_{i=1}^{k-1}(z-z_i)\). Differentiating the
sum against this frozen polynomial leaves only
the changes of weights by interior stationarity;
the derivative in \(h_i\) is the integral of the
absolute derivative on \((z_i,z_{i-1})\), positive.

As \(q\downarrow0\) we have
\begin{equation}\label{eq:omega-zero-top}
                q\, a(h/q)^k\longrightarrow C(h)
\end{equation}
also for convergent positive profiles with positive
limit. Indeed the moment equations at \(h_0=q\)
give \(q a^j\) as the signed \(j\)-th power sum
at the indexed knots in \([0,1]\), with the
extra weight \(q\) at one. Thus \(q a^k\) stays
bounded and \(q a^j\to0\) for \(j<k\).
Every subsequential limit of the indexed knots
satisfies the lower-order problem for \(h\), without
collisions by the sign-change argument in the proof
of Theorem~\ref{th:omega-exact}. This proves the limit.

Suppose \(u,v\) are nonzero nonnegative vectors
with every index of \(\operatorname{supp}u\)
smaller than every index of \(\operatorname{supp}v\),
and \(h-v>0\). We claim
\begin{equation}\label{eq:omega-one-way}
       C(h+u-v)\ge C(h)\quad\Longrightarrow\quad
       B(q,h+u-v)>B(q,h)\qquad(q>0).
\end{equation}
First take the strict premise. The conclusion holds
at small \(q\) by \eqref{eq:omega-zero-top}.
At any tie for fixed \(q>0\), join the two profiles
on the level set of \(B(q,\cdot)\) by
\(h+\alpha(t)u-tv\), \(0\le t\le1\).
There is a unique smooth \(\alpha(t)\in[0,1]\)
by coordinatewise strict increase, with
\(\alpha(0)=0,\ \alpha(1)=1\). Along it
\[
             \alpha'\sum_i u_i B_i=\sum_j v_j B_j>0 .
\]
Hence \eqref{eq:omega-influence} gives
\(\alpha'\sum_i u_i B_{0i}>\sum_j v_j B_{0j}\).
Integration shows that
\(B(q,h+u-v)-B(q,h)\) has strictly positive
derivative in \(q\) at any zero. It cannot have a
first zero after being positive near zero.
For a weak premise first increase \(u\) to
\((1+\varepsilon)u\), then let \(\varepsilon\downarrow0\)
to obtain nonnegativity everywhere. The same strict
derivative at a tie rules out any zero.
This proves the claim.

\subsection{A star-shaped domain and its radius}
For a profile \(h\) form the following open
domain \(D_h\) in the complex plane. In the upper
half-plane the sectors of angles
\((i-1)\pi/k<\theta<i\pi/k\), \(1\le i\le k\),
have radial bounds
\[
               r^k|\sin k\theta|<\pi h_i .
\]
Reflect to the lower half-plane and include all
of the intervening rays and the origin. We also
use nonsymmetric stars with independent positive
heights in each of the \(2k\) sectors. They are
simply connected proper plane domains. Let
\(R(D)\) be the conformal radius at zero, the
modulus of the derivative at zero of a conformal
map of the unit disk onto \(D\) fixing zero. Then
\begin{equation}\label{eq:omega-star}
                   R(D_h)=4(C(h)/k)^{1/k}.
\end{equation}

To see this use \(x=(2+\zeta+\zeta^{-1})/4\)
on the upper half unit disk; its image is the
lower half-plane. Write
\(\Phi(x)=\sum_i d_i\log(x-z_i)\) with arguments
in \((-\pi,0)\). The cell decomposition in the
proof of Theorem~\ref{th:omega-strip} applies
directly after the linear change of node scale:
each cell maps bijectively to a horizontal strip
bounded by the real axis and a line of imaginary
part \((-1)^i\pi h_i\) in the sector indexing
used here. Continue the \(k\)-th root of
\(-\Phi\) from near \(\zeta=0\), positive on
the positive real radius there. Each successive
cell maps to the next sector of \(D_h\), since
the strip half-rays alternate in sign and the
root function divides arguments by \(k\).
The side rays of the upper half disk map onto
the two real rays, allowing reflection to the
whole disk. The expansion
\[
               -\Phi(x)=\frac{C(h)}{k x^k}
                                      +O(x^{-k-1})
\]
at infinity gives derivative \(4(C(h)/k)^{1/k}\)
at zero, proving the formula.

Here are the two domain comparisons used below.
Polarization across a line through zero puts the
larger radius in each reflected pair of directions
in a chosen half-plane, the smaller in the other.
For a star polarized across a sector-compatible
axis (a line whose reflection permutes the sectors),
\[
                     R(D^{\rm pol})\ge R(D).
\]
Also, if \(D^+,D^-\) are obtained by taking just
the upper or just the lower half of \(D\), respectively,
and reflecting that half, then
\[
                     R(D)^2\le R(D^+)R(D^-).
\]
We include the energy argument. For a small
concentric closed disk of radius \(\rho\), minimize
Dirichlet energy \(\int|\nabla f|^2\) over
nonnegative Lipschitz functions compactly supported
in \(D\) and equal to one on the disk, using the
infimum as the capacity \(\mathrm{cap}_\rho(D)\).
Then
\[
       \mathrm{cap}_\rho(D)=
             \frac{2\pi}{\log(1/\rho)+\log R(D)+o(1)} .
\]
Indeed conformal change of variables preserves
energy and the inverse conformal map places the
disk between concentric disks of radii
\((1+o(1))\rho/R(D)\) in the unit disk. For a
concentric disk of radius \(r\) there, the capacity
is \(2\pi/\log(1/r)\) by Cauchy--Schwarz on each
radius and logarithmic cutoff functions.

Taking the pointwise maximum of \(f\) and its
reflection on the chosen side, and the minimum
on the other, gives an admissible function for
the polarized domain with unchanged energy.
For the other comparison reflect each half of
\(f\) separately instead. The two resulting energies
average to the original one, giving
\[
   2\mathrm{cap}_\rho(D)
           \ge\mathrm{cap}_\rho(D^+)+\mathrm{cap}_\rho(D^-).
\]
In these operations extend the function by zero;
compact supports stay inside the new domains since
maximum uses a union and minimum an intersection,
with unchanged values on the axis. Inserting the
capacity asymptotic and comparing coefficients
of \(\log^{-2}(1/\rho)\) proves both assertions.
For the general background on polarization see
\cite{Betsakos}, particularly the Green function comparison in
Section~4 there.

\subsection{The inversion nearest the middle}
Suppose \(h\) has an inversion and choose
\[
    g=\min_{\substack{1\le i<j\le k\\h_i<h_j}}
                              |i+j-(k+1)|,\qquad
    b=k-g .
\]
Thus \(2\le b\le k\).
For every \(1\le i\le k-b\) we have
\(h_i\ge h_{i+b}\), since
\[
             |2i+b-k-1|=|2i-g-1|<g
\]
in this range. Polarize \(D_h\) about the line
at angle \(b\pi/(2k)\), taking the larger heights
on the side containing the positive real ray.

Index the sectors separately on the upper and
lower halves by \(1,\ldots,k\), starting at
the positive real ray on each side. The upper
sectors paired among themselves have indices
\(i+j=b+1\); the lower sectors paired among
themselves have \(i+j=2k-b+1\). In each pair
the smaller index receives the greater height.
Sectors mapped onto themselves retain their height.
The remaining pairs consist of lower index \(i\)
and upper index \(i+b\) for \(1\le i\le k-b\).
The lower member is on the chosen side so these
pairs were already ordered and do not change.
This description follows by reflecting the sector
midpoints, and the radial factor \(|\sin k\theta|\)
is invariant under this reflection.

In particular both resulting half-profiles \(h^+,h^-\)
are permutations of \(h\). At least one changes
since an inversion attaining \(g\) belongs to
one of the two within-half families.
By the radius comparisons and \eqref{eq:omega-star},
\[
                       C(h^+) C(h^-)\ge C(h)^2 .
\]
Consequently some \emph{changed} half-profile
has \(C\) at least \(C(h)\), also if the other
half is unchanged. In this half all increases
precede all decreases, since each changed pair
straddles one common midpoint. That profile gives
the strict improvement \eqref{eq:omega-one-way}
for every \(h_0>0\). This proves
Theorem~\ref{th:omega-sorting}. Subtracting one
from each sorted height \(h_i\), \(1\le i\le k\),
gives its partition count.

\section{Several extreme roots from the same data}
\label{sec:omega-order}
Write \(F_j(n,k)\) for the supremum of
\(X_{(j)}/Y_{(j)}\), where parentheses denote descending
rank, entries are nonnegative, the first \(k\) ordinary
power sums match and the denominator is positive.
In particular \(F_1=F\).
For \(k\ge n\) every rank is determined. The next result
gives a finite formula at every rank where the ratio
is bounded, including suprema reached only in a limit.

\begin{theorem}\label{th:omega-order}
For \(1\le k<n\), the ratios are unbounded for
\(k<j\le n\). For \(1\le j\le k\) one has
\[
                1<F_j(n,k)\le j(n-j+1).
\]
The following finite maximum equals \(F_j(n,k)\).
\begin{enumerate}
\item Choose \(0\le q<j\) and put \(l=k-q\).
Take positive integer heights \(h_0,\ldots,h_l\)
of total \(d\le n-q\), with \(c=n-q-d\).
\item Use the decreasing ordered solution
\(x_0=1,x_1,\ldots,x_l,x_{l+1}=0\)
of \eqref{eq:omega-height} at order \(l\).
Write \(S_i=\sum_{b<i} h_b\).
\item For any \(i<l\) and integer \(0\le b\le c\) with
\(S_i<j-q-b\le S_i+h_i\), include
\(x_i/x_{i+1}\) in the maximum.
\end{enumerate}
\end{theorem}

Thus for simultaneous one-sided estimates of the largest
\(r\le k\) roots, with all individual multiplicative factors
measured against a common bound, the optimal worst factor
is \(\max_{j\le r} F_j(n,k)\).

Indeed, given the exact data one may take the minimum
of each rank over the compact feasible set. These
estimates are themselves nonincreasing. For \(j\le k\)
a zero at that rank is determined by \(e_j=0\), where
\(e_j\) is the \(j\)th elementary symmetric function of the
list, which the data determine;
estimate it by zero. The converse follows by taking
two feasible lists at the worst rank. This argument
is information-theoretic. It does not require the
estimated vector itself to be the beginning of a
single feasible list.

\begin{proof}
If \(j>k\), start from \(k\) distinct fixed positive
anchors and \(n-k\) zeros. Change the zeros to a common
small positive value in one list, and to a much smaller
positive value in the other. The \(k\) moment equations
can be kept exact by moving the \(k\) anchors of the
first list, by the implicit function theorem at zero
perturbation and the invertible scaled Vandermonde
Jacobian. Taking the two values to be \(t\) and
\(t^2\) proves divergence.

For \(j\le k\), every \((j-1)\)-subset of entries
admits at least one further entry as large as the
\(j\)-th one, so
\(j e_j(X)\ge X_{(j)}e_{j-1}(X)\).
Removing a smallest member from each \(j\)-subset
gives \(e_j(Y)\le(n-j+1)Y_{(j)}e_{j-1}(Y)\).
The elementary symmetric functions coincide through
order \(k\), proving the bound. Interchanging the
lists gives the reverse bound as well.

\emph{A finite maximizing pair.}
Suppose a strict supremum is attained by two finite
lists. Discard common entries to study the signed
support. If \(a=X_{(j)}>b=Y_{(j)}\), let \(b'\)
be the number of discarded entries at least \(a\).
Then \(b'<j\). In the remaining lists the entries at
rank \(j-b'\) are respectively at least \(a\) and
at most \(b\). The rank exists, because the first
list had at least \(j\) entries at or above \(a\).

The second entry is still positive by the elementary
symmetric function criterion. Padding with \(b'\)
common large entries and all other discarded entries
at zero realizes this new ratio at rank \(j\); hence
the reduced pair attains the supremum at its own rank
and length.

As in Theorem~\ref{th:omega-exact} there must be at
least \(k+2\) distinct signed locations. If at least
\(k\) of them are outside zero and the two specified
rank values, increase the specified numerator point
slightly while fixing the denominator point, adjusting
\(k\) other positive locations to preserve the moments.
The same Vandermonde argument gives a contradiction
while preserving order. Thus there are exactly \(k+2\)
locations including zero. Scaling the largest location
to one and orienting the sign from the top gives the
positive integer height description by the sign-block
proof. In this orientation the two lists, in decreasing
order, consist of successive pairs of runs of lengths
\(h_i\): in run \(i\) the values are \(x_i,x_{i+1}\)
if \(i\) is even, interchanged if \(i\) is odd.
This follows immediately by summing the jump
multiplicities. The relevant rank has positive smaller
value and therefore lies in a run \(i<k\).
This proves that an attained strict supremum occurs
in the formula with \(q=0\).

\emph{Escape of preceding entries.}
Normalize a maximizing sequence by \(Y_{(j)}=1\).
By the two-sided bounds for ranks through \(j\),
along a subsequence the same \(q<j\) largest entries
in each list diverge, while all the others have
finite limits. Write \(X',Y'\) for the limiting tails.
For each \(1\le i\le k-q\),
\[
                e_{q+i}(X)/e_q(X)\longrightarrow e_i(X') .
\]
Indeed divide numerator and denominator by the product
of the first \(q\) entries. Every term missing one of
these entries tends to zero and the remaining terms
give the claimed limit. The same applies to \(Y\).

Thus the tails agree through order \(l=k-q\).
The limiting ratio is their ratio at rank \(j-q\).

Conversely, any strict tail pair of length \(n-q\)
matching through degree \(l\) can be lifted to full
lists matching through \(k\) with that limiting ratio.
To see this, choose \(q\) distinct positive numbers
\(u_i\). Append \(u_i/t\) to the second list and
\((u_i+t^{l+1}v_i)/t\) to the first, with \(t\)
small and positive. In the tails take \(l\) distinct
positive signed locations to be adjustable, varying
all copies of each chosen value together in both lists.
These exist by the Vandermonde lower bound \(l+2\)
on the nonzero signed support, counting also any location
at zero. Write \(\Delta_m\) for the difference of tail
power sums at order \(m\) after those adjustments.
Use the equations
\[
       \Delta_m+
          t^{-m}\sum_i\big((u_i+t^{l+1}v_i)^m-u_i^m\big)=0
                    \qquad (1\le m\le k).
\]
For \(m\ge l+1\) multiply by \(t^{m-l-1}\).
The resulting system extends polynomially to zero.
There its first \(l\) equations are the original
tail matches with an invertible Jacobian in the
\(l\) chosen locations. The remaining \(q\) equations
are linear in \(v_i\) with matrix \(m u_i^{m-1}\),
also invertible by Vandermonde. Thus they determine
initial \(v_i\), and the full block triangular
Jacobian is invertible. The implicit function theorem
proves the lift. In particular, choosing \(q=j-1\)
and the strict top-ratio example of order \(k-j+1\)
proves that \(F_j(n,k)>1\).

The lifting property shows that the limiting tails
of a maximizing sequence are themselves a finite
maximizing pair. Applying the finite case with
\(n-q,k-q,j-q\) gives precisely the listed candidates.

Conversely realize each candidate by orienting its run
so that the larger entry is on the first side, padding
with \(b\) common large values and \(c-b\) zeros, and
then lifting. This proves the formula.
\end{proof}

\section{The sharp law for every ordered root}
\label{sec:omega-ranklaw}
Recall that \(F_j(n,k)\) denotes the supremal ratio
at descending rank \(j\) for two nonnegative lists of
size \(n\) with the first \(k\) power sums equal,
excluding a zero denominator at that rank.
Here \(1\le j\le k<n\). Write
\[
      s=n-k,\qquad L=\log(2s),\qquad m=k-j+1 .
\]

\begin{theorem}\label{th:omega-ranklaw}
With absolute comparison constants,
\[
   F_j(n,k)-1\asymp
    \begin{cases}
       \displaystyle\frac{L(j+L)}{km},& m\ge L,\\[5pt]
       s^{1/m},&m<L.
    \end{cases}
\]
Every such supremum is attained. For \(2\le j\le k\),
\[
                   F_j(n,k)> F_{j-1}(n-1,k-1).
\]
\end{theorem}

We give a refinement of Theorem~\ref{th:omega-order}.
For \(i<k\) consider just positive integer heights
\(h_0,\ldots,h_k\) satisfying
\begin{equation}\label{eq:omega-rank-split}
       \sum_{\ell<i}h_\ell=j-1,\qquad h_i=1,\qquad
                   \sum_{\ell>i}h_\ell=n-j .
\end{equation}
The maximum over these systems of \(x_i/x_{i+1}\)
in \eqref{eq:omega-height} equals \(F_j(n,k)\).
No padding or limiting escape is required.
In particular \(i\le j-1\), but equality in this
index constraint is not assumed.

\subsection{A positive first variation and strict lifting}
Normalize \(x_0=1,\ x_{k+1}=0\). Let \(d_\ell\)
be the alternating jump weights, positive at \(x_0\),
and put
\[
    P(z)=\prod_{\ell=1}^k(z-x_\ell),\qquad
    R(z)=z(z-1)P(z),\qquad
    C=\sum_{\ell=0}^{k+1} d_\ell x_\ell^{k+1}.
\]
Then \(d_\ell R'(x_\ell)=C>0\) by the moment
identities. For the relative gap in run \(i<k\)
choose a polynomial \(f\) with
\[
       f'(z)=\frac{x_i-x_{i+1}}{C}
              \frac{(z-1)P(z)}{(z-x_i)(z-x_{i+1})}.
\]
At all interior knots the numbers \(d_\ell f'(x_\ell)\)
are precisely the coefficients of the differential
of \(\log(x_i/x_{i+1})\) in the moving coordinates.
The same formula covers \(i=0\) with \(x_0\) fixed.
Thus, differentiating the moment identity with
this fixed test,
\[
    \partial_{h_l}\log(x_i/x_{i+1})
         =-(-1)^l\int_{x_{l+1}}^{x_l} f'(z)\,dz.
\]
By signs the derivative is strictly negative at
\(l=i\) and strictly positive at every \(l\ne i\).

Now add a single slot to each list and match one
more power sum. As in the lifting argument of
Theorem~\ref{th:omega-order}, take the new slots
on the positive and negative sides to be respectively
\[
               (1+t^{k+1}v)/t,\qquad 1/t .
\]
Move all copies of the \(k\) interior knots as
needed. Write \(\Delta_l\) for the signed moments
of the old slots after adjustment. The equations
\[
       \Delta_l+
         t^{-l}\big((1+t^{k+1}v)^l-1\big)=0
                                \qquad(1\le l\le k+1)
\]
have an analytic solution for small \(t\), since
at zero the first \(k\) rows have invertible knot
Jacobian, and the last has derivative \(k+1\)
in \(v\) at \(v=-C/(k+1)\).
Therefore \(\Delta_l'(0)=0\) for \(l<k\)
and \(\Delta_k'(0)=k C/(k+1)\).
Using \(f\) on the adjusted knots and its leading
coefficient \((x_i-x_{i+1})/(k C)\) gives
\[
       \left.\frac{d}{dt}\log\frac{x_i(t)}{x_{i+1}(t)}
                     \right|_{t=0}
                        =\frac{x_i-x_{i+1}}{k+1}>0 .
\]
Both new slots precede the old ranks. This strictly
improves the ratio at the shifted rank, orienting
the two lists to put the larger value first at that
rank.

Apply this observation by induction on \(j\).
For \(j=1\), \eqref{eq:omega-rank-split} follows
from Theorem~\ref{th:omega-exact}. Given the
split formula at rank \(j-1\), the strict lift
proves \(F_j(n,k)>F_{j-1}(n-1,k-1)\). Iteration
also excludes every candidate with \(q\ge1\) in
Theorem~\ref{th:omega-order}. For a candidate with
\(q=0\), consider its run \(i\) and all the
possibly padded ranks. If \(i>0\), reduce \(h_i\)
to one and increase the total heights before and
after \(i\) to \(j-1,n-j\), respectively.
Both increases are nonnegative by the rank
condition, so the ratio cannot decrease by the
variation formula. If \(i=0\) and \(j>1\), reduce
\(h_0\) to one and increase the total heights
afterwards to \(n-j\), which again cannot decrease
the ratio. The resulting candidate is at most
\(F_1(n-j+1,k)\), hence at most
\(F_1(n-j+1,k-j+1)\), already strictly beaten by
the iterated lift. This proves the split formula
and attainment.

\subsection{Harmonic measure of a block of runs}
Write \(N=k+1\), and use the angular coordinates
\(x_i=(1+\cos\theta_i)/2\),
\(0=\theta_0<\cdots<\theta_N=\pi\).
The cell map of Section~\ref{sec:omega-sorting}, now with \(N\) sectors in
each half, identifies the unit disk conformally
with the star
\[
             r^N|\sin N\varphi|< h_i
             \qquad
             (i\pi<N\varphi<(i+1)\pi)
\]
and its reflection. Here we scaled away the
common factor \(\pi\) on the right. The origin
maps to itself, and the boundary arcs of the
upper half correspond exactly to the intervals
\((\theta_i,\theta_{i+1})\) on the unit circle.
In particular an arc has harmonic measure
\((\theta_{i+1}-\theta_i)/(2\pi)\) from zero.
The sector rays and the origin are included in
the domain, and the finitely many boundary ends
at infinity have zero harmonic measure by the
disk parametrization.

We spell out uniform estimates on this measure.
Use the cylindrical variables
\[
        u=N\log r,\qquad v=N\varphi
                             \pmod{2\pi N}.
\]
The wall in a sector of width \(\pi\) is
\[
                 u=\log h_i-\log|\sin v| .
\]
All heights used below are at least one. The
exit distribution from zero is obtained by starting
at \(u=0\) with uniform \(v\), and then using
independent one-dimensional Brownian motions in
\(u,v\), with \(v\) wrapped around the cylinder.
Indeed the unit disk lies inside the star, the
first hit of its circumference from zero is uniform
and the logarithmic map preserves harmonic measure.
Equivalently, apply the mean-value formula on circles
increasing to radius one and conformal invariance
of harmonic functions. The finitely many wall
contacts on that circle have zero starting
probability. Exit occurs almost surely; for example,
each return to \(u=0\) has a positive chance
uniformly in \(v\), for the fixed finite profile,
of rising above all the wall minima and traveling
horizontally by more than \(\pi\) there.

\begin{lemma}\label{lem:omega-rank-block}
Consider a contiguous block of \(v\)-width \(W\)
made up of whole sectors.
\begin{enumerate}
\item If outside the block all heights are at most
\(H\), its exit probability is at most
\[
                      C\frac{W+\log(2H)}{N}.
\]
\item If the block has width \(2\pi M\)
with \(1\le M<N\) an integer and all heights
inside the block are at most \(s\), its exit
probability is at least
\[
                      c\frac{M}{N}s^{-1/(2M)} .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For the upper bound compare on the same path to
the domain with every height equal to \(H\).
If the initial domain exits in the block, the
comparison path must either exit there or reach
\(u\ge0\) in the block before its own exit.
Starting anywhere in this latter set, with absolute
probability at least \(c>0\) the comparison exit
belongs to the block enlarged on either side by
\(C(1+\log H)\). In detail, put \(D=1+\log H\).
Within time \(2D^2\), require the vertical increment
to exceed \(2D\) throughout the last \(D^2\) units
of time, and the horizontal increment to remain
bounded by \(10D\) throughout, with a change of
at least \(4D\) during the last \(D^2\) units.
This event has a fixed positive probability by
Brownian scaling and independence, and it forces
exit since the horizontal path must cross a sector
midpoint if it has not already exited.
By the strong Markov property the desired probability
is bounded by a constant times the comparison
probability of exit in that enlarged block.
Equal heights give equal exit probability per
sector by rotation, proving the upper bound.

For the lower bound write \(z\) for the horizontal
coordinate relative to the block center, with
\(|z|<\pi M\), and put \(T=2+\log s\).
Consider the harmonic function
\[
                 e^{(u-T)/(2M)}\cos(z/(2M))
                       \quad (u<T,\ |z|<\pi M).
\]
It vanishes on the sides and is bounded by one.
Stop when the path first reaches the wall, a
side or the upper edge \(u=T\). The function
there is bounded by a constant times the conditional
probability of exiting in the block. At a wall
or side this is immediate. For the upper edge
we justify the bound even arbitrarily close to
the sides. A surviving point there is within
distance \(\arcsin(e^{-2})<1/4\) of a sector seam
in the \(v\)-coordinate. From that point consider
a small rectangle in \(|u-T|<1\) with horizontal
coordinate between \(-1/2\) and \(1/2\) relative
to this seam. If the seam is at the edge of the
block use only the half-rectangle pointing inward.
The probability to reach the inward vertical edge
at distance \(1/2\) from the seam before any other
edge is at least
\[
                      c\min\{1,\pi M-|z|\}.
\]
Indeed in horizontal coordinates \(0<w<d\) on
the rectangle, directed toward that edge, use
the harmonic minorant
\[
             \cos\big(\pi(u-T)/2\big)
                     \frac{\sinh(\pi w/2)}{\sinh(\pi d/2)}.
\]
Here \(d=1\) or \(1/2\), and at an interior seam
either direction suffices. Reaching the edge
forces a wall hit inside the block, since
\(\sin(1/2)>e^{-1}\). This proves the required
bound by comparison with \(\cos(z/(2M))\).

The bounded harmonic stopping identity therefore
gives an exit probability from \(u=0\)
of at least \(c e^{-T/(2M)}\cos(z/(2M))\)
throughout the block. Integrating over uniform
horizontal starting points proves the lower bound.
\end{proof}

\subsection{Sharp bounds at the marked run}
Take a profile of \eqref{eq:omega-rank-split}
and write \(M=k-i\). Then
\[
       M\ge m,\qquad
       \sum_{l<i}(h_l-1)=j-1-i=M-m .
\]
In particular all previous heights are at most
\(M\), and every height is at most \(s\).
Apply Lemma~\ref{lem:omega-rank-block} to the
reflected double block about \(v=N\pi\)
of the \(M\) sectors following \(i\), and also
to the double block including sector \(i\).
Part~(2) for the block following \(i\) and part~(1) for
the block including \(i\) give
\begin{equation}\label{eq:omega-rank-angles}
  \pi-\theta_{i+1}\ge c (M/N)s^{-1/(2M)},\qquad
  \pi-\theta_i\le C M/N .
\end{equation}
Part~(1) for the single sector \(i\), and for the block of
the sectors up to \(i\) with their reflections, with
\(H=s\), gives
\[
        \theta_{i+1}-\theta_i\le C L/N,\qquad
        \theta_{i+1}\le C(j+L)/N .
\]
It follows from \eqref{eq:omega-rank-angles}
that \(x_i/x_{i+1}\le C s^{1/M}\), proving
the claimed upper bound when \(m<L\).
If \(m\ge L\), then \(x_{i+1}\asymp (M/N)^2\).
Using the preceding estimates in
\[
 x_i-x_{i+1}=
    \sin\frac{\theta_i+\theta_{i+1}}2
                      \sin\frac{\theta_{i+1}-\theta_i}2
\]
gives \(x_i-x_{i+1}\le C(j+L)ML/N^3\), since
\(\sin t\asymp t(\pi-t)\) on \([0,\pi]\).
Dividing by \(x_{i+1}\) and using \(M\ge m\)
proves the other upper bound.

For \(m<L\) the lifting inequality gives
\[
                        F_j(n,k)\ge F(m+s,m).
\]
Here and below \(F\) is the original largest-root
ratio. By \eqref{eq:omega-cosh},
\(\operatorname{arcosh}(2F(m+s,m)-1)
       \ge(\log(4s)-o(1))/m\) as \(s\to\infty\).
The right hand side is bounded away from zero
in this range, so \(F(m+s,m)-1\ge c s^{1/m}\).
The remaining bounded \(s\) involve only finitely
many \(m\), with strictly positive gaps.

Finally let \(m\ge L\). Choose \(i=j-1\),
assign height one through the marked run, and
put all the excess height \(s-1\) in the \(m\)
following sectors. Then
\(\theta_i\ge i\pi/N\) by comparison with the
all-ones domain: a path hitting the unchanged
prefix there still exits there in the enlarged
domain. The same holds for the marked sector.
We claim one can ensure
\begin{equation}\label{eq:omega-rank-longarc}
                   \theta_{i+1}-\theta_i\ge cL/N .
\end{equation}
The all-ones comparison suffices for bounded \(L\).
For \(L\ge16\) set \(q=\lfloor L/8\rfloor\),
distribute the excess as evenly as possible among
the first \(q\) following sectors, and leave the
rest at one. In these \(q\) sectors
\(\log h_l\ge L/2\) since
\(h_l\ge(s-1)/q\).
Measure \(v\) from the seam between the marked
sector and this group of \(q\) sectors, with
the group on the positive side. Starting at
\(u=0\) and \(q/4\le v\le q/2\), there is an
absolute positive probability of remaining in
\(0<v<q,\ u<3q\) until reaching \(v=0\)
at height \(q<u<2q\), then reaching
\(v=-q\) before leaving \(q/2<u<3q,\ v<q\).
For example, after rescaling space by \(q\)
and time by \(q^2\), require the two coordinates
to follow small tubes about piecewise linear
increments first going straight up by \(3/2\),
then left by two. The positive probability here
and in the earlier comparison follows already
by prescribing Gaussian increments on finitely
many short intervals and bounding each independent
Brownian bridge fluctuation on its interval.

Before crossing \(v=0\) no exit is possible on
this event. Since \(q\ge2\), the path must encounter
the marked wall before reaching the midpoint
\(v=-\pi/2\). Thus the exit probability
in the marked sector is at least \(cq/N\), proving
\eqref{eq:omega-rank-longarc}. Now \(M=m\),
\((\theta_i+\theta_{i+1})/2\ge c(j+L)/N\),
and the complementary angle is at least \(cm/N\)
by \eqref{eq:omega-rank-angles}. The sine identity
and \(x_{i+1}\le C(m/N)^2\) yield the desired
lower bound and finish Theorem~\ref{th:omega-ranklaw}.

\section{Joint recovery by a single feasible polynomial}
\label{sec:omega-joint}
Suppose the exact input consists of the first \(k\)
elementary symmetric functions of a nonnegative list
of size \(n\), equivalently its first \(k\) power sums.
For \(1\le j\le k<n\) use the loss
\[
        \max_{1\le i\le j}\max\left\{
           \frac{Z_{(i)}}{X_{(i)}},\,
           \frac{X_{(i)}}{Z_{(i)}}\right\},
\]
where \(X\) is any possible list generating the input
and \(Z\) is the estimate. A matched zero pair has
loss one, and a zero against a positive value has
infinite loss. Write \(\mathcal R_j(n,k)\) for the
minimax factor when \(Z\) must itself be a single
nonnegative list matching all the input data, that is, for
the supremum over all admissible data of the infimum over
feasible \(Z\) of the supremum over feasible \(X\) of this
loss.
This is a question of information, without
a computational complexity requirement.

\begin{theorem}\label{th:omega-joint}
For \(s=n-k,\ L=\log(2s),\ d=k-j+1\) one has
\[
   \mathcal R_j(n,k)-1\asymp
    \begin{cases}
      \displaystyle \frac{L(j+L)}{kd},& d\ge L,\\[5pt]
      s^{1/(2d)},&d<L .
    \end{cases}
\]
Thus the constraint of a common feasible completion
costs at most an absolute constant in the excess over
one of the best simultaneous two-sided factor.
In fact for every \(j\le k<n\) there is a feasible
estimator with factor at most \(C(s+d)^{1/(2d)}\).
\end{theorem}

For unrestricted estimates the exact worst two-sided
factor is \(\sqrt{\max_{i\le j} F_i(n,k)}\) by
taking the geometric means of the lower and upper
endpoints at each rank. These estimates are ordered.
The lower bound follows at a single input giving
the extremal ratio, since a common estimate between
any two positive values incurs at least the square
root of their ratio. The issue in the theorem is
that different rank endpoints need not be realized
by the same polynomial. We use an interval property
of the moment fiber, followed by a separate
quantitative bound relating different ranks.

\subsection{A common plateau}
Connectedness in the ordered nonnegative integer-power
setting is also given by Acevedo, Blekherman, Debus
and Riener \cite[Lemma~2.12]{ABDR}.
We include the argument used for the extension below.
Call the set of ordered nonnegative lists with the
given data the fiber, and denote its minimum and
maximum at descending rank \(i\) by \(l_i,u_i\).
These endpoints exist by compactness using the
first moment. For \(i\le k\), whether that coordinate
is zero is fixed by the data, since \(e_i=0\)
is equivalent to having fewer than \(i\) positive
entries.

\begin{lemma}\label{lem:omega-plateau}
Every nonempty fiber is connected. Whenever
\(1\le a\le b\le n\) and \(l_a\le t\le u_b\),
there is a single feasible list with entries
\(a,\ldots,b\) all equal to \(t\).
\end{lemma}
\begin{proof}
The following elementary argument suffices for
connectivity. Each connected component is closed,
so choose on each a minimizer of the next power
sum of degree \(k+1\). For two different such
lists \(X,Y\), the cumulative count difference
\(H(r)=\#\{i:X_i>r\}-\#\{i:Y_i>r\}\)
is nonzero and orthogonal to all polynomials of
degree less than \(k\) on the positive half-line.
Thus it has \(k+1\) successive alternating signs.
Choose positive test points in descending order
with these signs, avoiding all entries, and assume
the first sign is positive by exchanging lists.

Select from \(X\) one entry above the first test
point and two entries between the corresponding
test points for each transition from negative to
positive. These exist because an integer count
difference increases by at least two. If \(k\)
is odd, the last sign is negative, so take one
more entry of \(X\) below the last test point,
possibly zero. This gives \(k+1\) entries.
The only possible repetitions are pairs at
positions \(2,3\), \(4,5\), and so on in
descending order. For even \(k\) all selected entries are strictly positive.

For the monic polynomial \(P\) on the selected
roots, \(P+\epsilon\) has all roots nonnegative
and real for sufficiently small \(\epsilon>0\).
Indeed each double root is a strict local maximum
at zero value, and a zero root, possible only
as the last simple root at even degree, moves to
the right. All other simple roots persist by continuity.
This gives a continuous change in the fiber,
reordering if necessary. Newton's identities
leave the first \(k\) power sums unchanged and
decrease the next by \((k+1)\epsilon\).
This contradicts the minimizing property on
the component, proving connectivity.

For \(a=b\) the assertion follows by projection
onto one coordinate. For a longer interval first
obtain a list with ranks \(a,\ldots,b-1\) equal
to \(t\), and another with ranks \(a+1,\ldots,b\)
equal to \(t\), by induction. Remove \(b-a\)
copies of \(t\) from each. The resulting lists
have the same moment data and their entries at
rank \(a\) lie on opposite weak sides of \(t\).
By connectivity in the shorter length there is
a list with that rank equal to \(t\). Restoring
the removed copies proves the result.
\end{proof}

\subsection{A bound relating different ranks}
\begin{lemma}\label{lem:omega-tail-rank}
Let \(1\le i\le j\le k<n\).
If two lists \(X,Y\) with the same first \(k\)
power sums differ by at least a factor of two
at rank \(i\), with a positive larger value, then
\[
       \max(X_{(i)},Y_{(i)})
              \le C(n-j+1)^{1/(k-j+1)} Y_{(j)}
\]
for an absolute \(C\). Either list may be used
on the right.
\end{lemma}

\begin{proof}
Scale so that the larger entry at rank \(i\)
equals one. Put
\[
                  \tau=Y_{(j)},\qquad J=j-1,\qquad
                  d=k-J,\qquad B=n-J.
\]
The case \(\tau=0\) is impossible: the lists would
have at most \(j-1\) positive entries each and
coincide by Newton's identities. Assume
\(\tau<1/4\) and \(B\tau^d\le1\), the other cases
being immediate. Take the sign of the cumulative
difference \(H\) so that \(H\ge1\) throughout
\((1/2,1)\). Again \(H\) annihilates all
polynomials of degree at most \(k-1\) under
Lebesgue integration on \((0,\infty)\).

On \((\tau,\infty)\) put a point at each sign
change of \(H\), ignoring zeros. If a zero interval
separates opposite signs, choose the endpoint where
the new sign begins when scanning from infinity
downward. Write \(\mathcal Z\) for these points
and let
\[
      p(x)=\#\{z\in\mathcal Z:z>x\},\qquad
      r(x)=J-p(x)\qquad (x\ge\tau).
\]
Up to endpoints of intervals, by this stage both
lists have supplied at least \(p(x)\) entries above
\(x\). Indeed the first sign takes one unit, each
transition takes at least two units from the
alternating sides. Thus \(p(x)\le J\) because
\(Y\) has at most \(J\) entries above \(\tau\).

We need a local version of this count:
\begin{equation}\label{eq:omega-tail-count}
                 r(x)\le C d\sqrt{x}\qquad(x\ge R_0),
\end{equation}
where \(R_0>2\) is a large absolute constant.
The quantity \(r(x)\) counts how many of the
\(J\) possible changes are still available below
\(x\), including any unused ones.

\emph{Controlling the distant changes.}
Set \(D=\sup_{x\ge R_0}r(x)/\sqrt{x}\).
We will show \(D\le C d\).
Choose \(R\ge R_0\) with \(r(R)\ge D\sqrt R/2\)
if \(D>0\). For
\[
                  A(x)=\prod_{z>R,\ z\in\mathcal Z}(1-x/z)
\]
one has
\[
       \sum_{z>R,\ z\in\mathcal Z}\frac1z
          =\int_R^\infty\frac{\#\{z:R<z\le v\}}{v^2}\,dv
          \le 2D/\sqrt R .
\]
Consequently \(A(x)\) lies in \([0,1]\)
on \([0,R]\), and is at least
\(\exp(-4D/\sqrt R)\) on \([0,1]\).
On \((R,\infty)\), the product \(H A\) has
only one weak sign, so multiply \(A\) by a
factor \(A_1(x)\) equal either to one or to
\(1-x/R\) to make it nonnegative there.

One additional factor \(A_2\) will ensure the
needed lower estimates on the rest of the line.
If \(H=N_X-N_Y\), where \(N_X(x)=\#\{l:X_l>x\}\),
take \(A_2=1\). Otherwise \(X_{(i)}\le1/2\)
and \(A_2(x)=x-X_{(j)}\). This is positive
above \(1/2\). On \((\tau,X_{(j)})\) it flips
the necessarily negative difference \(N_Y-N_X\).
Thus on \((\tau,R)\) the negative part of
\(H A A_1 A_2\) is bounded by
\[
                     (1+x)r(x)
       \le (1+x)D\sqrt{\max(x,R_0)} .
\]
Indeed in the second case above \(X_{(j)}\)
both counts are between \(p(x)\) and \(J\);
in the first case only \(N_Y\le J\) is needed.
On \([0,\tau]\) the absolute value is at most
\(B+D\sqrt{R_0}\), since the two counts lie
between \(p(\tau)\) and \(n\).
On \([2/3,5/6]\) the product is at least
\(c\exp(-4D/\sqrt R)\).

\emph{A polynomial concentrated in the visible gap.}
For a large absolute \(A_0\) there is a real
polynomial \(Q\) of degree at most
\(q=\lceil A_0\sqrt R\rceil\) with the following
bounds, with \(C_1,c_1>0\) independent of \(A_0,R\):
\[
 \begin{aligned}
  |Q(x)|&\ge1/2
      &&\text{on an interval of length \(c_1/A_0\)
                          inside \([2/3,5/6]\)},\\
  |Q(x)|&\le (C_1/A_0)(1+x)^{-1/2}
      &&(0\le x\le R,\ x\notin(1/2,1)).
 \end{aligned}
\]
For this take \(x=R(1-\cos\theta)/2\), and
let \(\theta_0\) correspond to \(x=3/4\).
With \(D_q(t)=1+2\sum_{l=1}^q\cos(lt)\), use
\[
              Q=\frac{D_q(\theta-\theta_0)
                           +D_q(\theta+\theta_0)}{2q+1}.
\]
This is a polynomial by the cosine addition law.
On the indicated exterior range the distances
of both arguments to \(2\pi\mathbb Z\) are
at least \(c\sqrt{(1+x)/R}\).
Indeed \(\sqrt{x/R}=\sin(\theta/2)\), and
\(|\sqrt x-\sqrt{3/4}|\ge c\sqrt{1+x}\) there.
Use the sine quotient for \(D_q\) to conclude.
For \(|\theta-\theta_0|\le1/(4q)\) the normalized
first kernel is at least \(\cos(1/4)\), the second
is \(O(1/A_0)\), and the change of variables
gives the stated interval.

Suppose \(D\) is larger than a sufficiently large
constant times \(d\). Put
\(h=\lfloor(r(R)-2)/(2q)\rfloor\).
Then
\[
             D/(20A_0)\le h\le D/A_0,\qquad h\ge d+3,
\]
by increasing that constant. The polynomial
\[
                 x^{d-1} A(x) A_1(x) A_2(x) Q(x)^{2h}
\]
has degree at most \(d-1+p(R)+2+2qh\le k-1\).
Its integral against \(H\) is zero. The positive
part of this integral is at least
\[
       \frac{c}{A_0}(2/3)^{d-1}
                     \exp(-4D/\sqrt R)\, 4^{-h}.
\]
There is no negative part above \(R\) or in
\((1/2,1)\). The part below \(\tau\) is bounded
in absolute value by
\((B+D\sqrt{R_0})\tau^d(C_1/A_0)^{2h}\).
On \((\tau,R)\) the negative part integrates to
at most \(C D\sqrt{R_0}(C_1/A_0)^{2h}\), by
\(h\ge d+3\) and the bound by
\((1+x)D\sqrt{\max(x,R_0)}\) above.
These estimates are contradictory: first choose
\(A_0\) large enough that \((C_1/A_0)^2<1/100\),
then \(R_0\) so large that \(4D/\sqrt{R_0}\le h\),
and then the lower threshold on \(D/d\) large
enough to absorb the fixed factors and the linear
factor in \(D\). Here \(B\tau^d\le1\).
This proves \eqref{eq:omega-tail-count}.

\emph{Using all changes.}
Now the polynomial
\[
                 \pm x^{d-1}\prod_{z\in\mathcal Z}(1-x/z)
\]
has degree at most \(k-1\), and we choose its
sign to agree with \(H\) on \((\tau,\infty)\).
Its absolute value on \([2/3,5/6]\) is at least
\(\exp(-C d)\). Indeed there is no change point in
\((1/2,1)\), so the factors for \(z\le R_0\)
each have modulus at least \(1/6\), and there
are at most \(r(R_0)=O(d)\) such factors.
The factors with \(z>R_0\) have the previous
product bound at \(R_0\). On \((0,\tau)\)
the absolute polynomial is at most \(x^{d-1}\)
and \(|H|\le B+O(d)=O(B)\).
Orthogonality gives
\(\exp(-C d)\le C B\tau^d\), as required.
\end{proof}

\subsection{A simultaneous choice}
For a given input put
\(R=C_0(n-j+1)^{1/(2d)}\) with \(C_0>4\)
sufficiently large. Call a rank \(i\le j\)
uncertain if \(u_i>R l_i\). If there are none,
choose any feasible list. Otherwise let \(a,b\)
be the first and last uncertain ranks.
Take a feasible list \(Y\) with \(Y_{(b)}=l_b\).
If \(Y_{(a)}\le u_a/2\), compare with a list
attaining \(u_a\). Otherwise compare with a list
attaining \(l_a\); these also differ by a factor
at least two at rank \(a\).
Lemma~\ref{lem:omega-tail-rank}, used at \(a,b\),
shows
\[
          u_a\le 2C(n-b+1)^{1/(k-b+1)}l_b\le R^2 l_b.
\]
For the last inequality use
\(n-b+1=s+(k-b+1)\) and the decrease of
\((s+x)^{1/x}\) for \(s\ge1,x\ge1\).
Thus
\[
                l_a< u_a/R \le R l_b < u_b .
\]
Choose a common value \(t\) between the two middle
numbers, and use Lemma~\ref{lem:omega-plateau}
to attain it at every rank from \(a\) to \(b\)
in a single feasible list. These ranks all have
error at most \(R\) by monotonicity of the endpoints,
and all other requested ranks have that guarantee
for every feasible list.

This proves the upper bound when \(d<L\),
since \((s+d)^{1/(2d)}\le C s^{1/(2d)}\)
in this range. For \(d\ge L\) simply choose
any feasible list and apply Theorem~\ref{th:omega-ranklaw}
at each requested rank. The expression in the
first regime is increasing in the rank and bounded
by an absolute constant there. Finally
\(\sqrt{F_j(n,k)}-1\) gives the matching lower
bounds in both regimes, completing the proof of
Theorem~\ref{th:omega-joint}.

\section{Weighted fibers with separate coordinate bounds}
\label{sec:omega-boxes}

There is a useful extension of the variation argument
behind the common plateau, including arbitrary fixed
rank weights. For background on power-sum fibers on
the nonnegative ordered chamber see
\cite{ABDR}, especially Remark~2.11 and Lemmas~2.12 and~2.29
there.
They include connectedness results for integer
powers and discuss the earlier work of Arnold, Givental,
Kostov and Ursell; see the references there.
See also \cite[Lemma~2.1]{Sadahiro} for a signed-count
argument on the fourth-moment endpoints with
three prescribed ordinary power sums.
We give a direct argument that handles moving coordinate
boxes, rank weights and real exponents together.
It also constructs a continuous choice for joint
multiplicative estimation.

Let \(w_1,\ldots,w_n>0\) be weights attached to
the ranks in descending order. Take real exponents
\(p_1<\cdots<p_k<p_*\). Put \(f_p(x)=x^p/p\)
for \(p\ne0\), \(f_0(x)=\log x\), and
\[
                    M_p(X)=\sum_i w_i f_p(X_i).
\]
Use a compact interval \(I\subset(0,\infty)\);
if \(p_1>0\), we can also take \(I=[0,b]\) with
\(b>0\). A fiber consists of the descending lists
\(X\in I^n\) with given values of \(M_{p_1},\dots,M_{p_k}\).
Intersect it with any box \(\prod_i[A_i,B_i]\)
of closed intervals in \(I\), allowing singletons.
Zero exponents in this formulation concern positive
entries only.

\begin{theorem}\label{th:omega-boxes}
For fixed \(I,n\) and exponents, every nonempty
such intersection has the following properties.
\begin{enumerate}
\item It depends continuously in the Hausdorff metric
on the moment data, the positive weights and the
box endpoints, on their feasible domain.
\item \(M_{p_*}\) has a unique minimizer there.
The same minimizer works for every higher exponent
\(p_*>p_k\) and depends continuously on the data
in the first assertion.
\item The intersection is contractible. Any two
of its points admit a continuous path inside it
monotone in every coordinate.
\end{enumerate}
In the full fiber without additional coordinate bounds,
let \(l_i,u_i\) be the attained endpoints at rank \(i\).
For any \(a\le b\) and \(l_a\le t\le u_b\), a single
feasible list has \(X_a=\cdots=X_b=t\).
\end{theorem}

\subsection{A simultaneous direction towards another list}
In the case \(0\in I\), use \(y=x^{p_1}\)
as the coordinate at every slot, including in the
boxes. Then the derivatives of the functions in the
new coordinate are positive multiples of powers
with increasing exponents, the smallest being zero.
Otherwise use the original coordinate, where the
derivatives are \(x^{p-1}\). In the proof write
\(g_1,\ldots,g_{k+1}\) for the functions in the
chosen coordinate, the last one for \(p_*\).
They are \(C^1\) on the closed interval and smooth
in its positive part. At a zero endpoint extend
them to the left by their affine tangent if needed.

Any nontrivial combination of the first \(r\)
derivatives has at most \(r-1\) zeros, counting
multiplicity at positive points. This follows by
division by the lowest power and Rolle's theorem,
inductively. A zero endpoint, counted once, is
allowed when the smallest exponent is zero:
it forces that constant term to vanish. Thus the
evaluation determinant of these \(r\) derivatives
at distinct increasing points is nonzero, and
positive by continuously deforming the exponents
to \(0,1,\ldots,r-1\). This remains true when an
adjacent pair coalesces at a positive point, using
the derivative of the column as second column
after confluence. The limiting sign follows by a
difference quotient and nonvanishing follows from
the zero count. Several disjoint pairs may coalesce
at once.

For two different feasible lists \(X,Y\), form
the difference of their weighted counts strictly
above a point. Its sign is the sign of the ordinary
count difference because the successive partial
weight sums are strictly increasing and common
to both lists. This difference is orthogonal under
integration to the first \(k\) derivatives.
Hence it has at least \(k\) changes of sign:
otherwise a combination of the first \(r+1\)
derivatives with zeros at the \(r<k\) transitions
has the required matching sign, since its zeros
are simple and it has no others.

Take \(k+1\) descending test points with alternating
signs, avoiding all entries. For each positive
sign at \(t\), select from \(X\) the rank \(N_X(t)\),
where \(N_X\) denotes the ordinary count above \(t\).
For each negative sign select rank \(N_X(t)+1\).
These ranks strictly increase: for a negative
followed by a positive the count in \(X\) must
increase by at least two, and the reverse transition
needs no increase. At each selected rank the
coordinate of \(X\) can move strictly towards its
counterpart in \(Y\) within its box. A positive
sign calls for decreasing the last copy of a value,
and a negative sign for increasing the first copy.
Thus if two selected values coincide they are
selected successively at a negative and a positive
sign, are strictly positive, and can move apart
without disturbing any unselected equal copies.

We prove that there is a continuous motion from \(X\)
in precisely these directions on the selected ranks,
keeping all other coordinates fixed and preserving
the first \(k\) moments. For a first positive sign,
the higher moment decreases, and for a first negative
sign it increases. Moreover a small fixed nonzero
change of this higher moment in the prescribed
direction remains possible for all sufficiently
nearby feasible starting lists, weights and boxes,
also retaining strict movement in each of the same
directions.

For distinct selected values the Jacobian of the
\(k+1\) moments is a positive column scaling of
the derivative evaluation matrix. Its inverse
has alternating signs \(+,-,+,\dots\) in the last
column by the minor formula in descending order.
The implicit function theorem proves the assertion.
For each coincident pair of weights \(A,B\), use
the weighted center \(c\) and squared separation
\(s\), writing the upper and lower coordinates
as
\[
        c+\frac{B}{A+B}\sqrt s,\qquad
        c-\frac{A}{A+B}\sqrt s .
\]
The contribution to each moment is \(C^1\)
up to \(s=0\), with the two derivative columns
at zero given by
\[
                (A+B)g'(c),\qquad
                      \frac{AB}{2(A+B)}g''(c),
\]
in vector notation. This follows by Taylor
expansion, and a \(C^1\) extension through zero
is given on the negative side by the constant
and linear terms in \(s\). The full Jacobian
remains invertible by confluence.

For each unpaired coordinate the relevant inverse
entry retains its strict sign by continuity and
the nonzero confluent minor. The squared separation
increases strictly for the prescribed sign of
the change in the higher moment. Indeed, with
the selected values initially distinct and close,
its derivative equals twice the separation times
the difference of the two coordinate derivatives,
which has the asserted sign by the preceding
alternation. In the limit the inverse entry for
\(s\) is nonzero since its minor deletes the
second column of this pair and the last row.
Thus in the chosen direction every such \(s\)
has derivative bounded below by a positive constant
locally. The center derivatives are bounded, so for
small \(s\) the two coordinates move strictly
apart. This also covers nearby starts with a
small positive separation.

All these motions may be taken uniformly short:
the original strict inequalities towards \(Y\)
leave room in the indicated direction under small
perturbations of the boxes. A selected copy moving
down has a strict gap to the next lower value,
and a selected copy moving up has a strict gap
to the preceding higher value, except that at
an end there is no neighbor on that side.
Any initially equal copies left fixed are on the
opposite side from the motion. Thus ordering is
preserved also in nearby instances. These arguments
prove the asserted stable motion.

\subsection{Continuity and contraction}
Compactness gives a minimizer. If two points
were minimizers, even for different higher
exponents, choose their order so the first test
sign is positive. The motion decreases the
higher moment being minimized by the first
point, a contradiction.

For Hausdorff continuity the upper inclusion
under passage to a limit follows from compactness
and the equations. For the reverse inclusion
fix any feasible limit list \(Y\), and choose a
closest list in each approaching feasible
intersection in the sum of coordinate distances.
If these lists stay away from \(Y\), a subsequence
converges to a distinct feasible \(X\) at the
limit. The stable motion just proved, using either
sign at the first test point, gives a strictly
closer list for every sufficiently late member
of this subsequence. Indeed take one fixed short
change of the higher moment as justified above,
with no moved coordinate passing its counterpart
in \(Y\). This is impossible. Compactness of the
limiting intersection makes the reverse inclusion
uniform. Continuity of the unique minimizer follows.

For a contraction let \(Y\) be that minimizer.
Starting at \(X\), use at time \(t\in[0,1]\)
the minimizer in the box between \(X\) and
\((1-t)X+tY\), using coordinatewise lower
and upper endpoints. This box is always feasible
since it contains \(X\). Continuity follows from
the preceding result, and the endpoints of the
motion are \(X,Y\). In particular every nonempty
box intersection is connected. Between any two
feasible points take their coordinatewise box
and find in it a point halfway between them in
the sum-of-distances metric, by connectedness and the
intermediate value theorem.
The distances to the two endpoints sum exactly
to their distance because of the box condition.
Iterate on the resulting smaller boxes. The
dyadic assignments extend continuously to the
whole interval since distances halve at each
step, and every coordinate is monotone.

\subsection{Recovering a common value with unequal weights}
We prove the last assertion of
Theorem~\ref{th:omega-boxes} by induction on \(b-a\).
The singleton case follows from connectivity.
Otherwise there are lists with \(a,\ldots,b-1\)
equal to \(t\) and with \(a+1,\ldots,b\) equal
to \(t\), respectively. Replace the whole block
by one variable \(z\), retaining all outside
weights and the ordering. The new contribution
of that variable to each moment is
\[
   \left(\sum_{i=a}^b w_i\right)g(t)
       +\begin{cases}
        w_b(g(z)-g(t)), & z\le t,\\
        w_a(g(z)-g(t)), & z\ge t.
       \end{cases}
\]
The two preceding lists give solutions on opposite
weak sides. If no solution has \(z=t\), compactness
gives a minimizer of the modified higher moment
on each side, strictly away from the transition.

Compare the two shorter lists by the count argument.
At every probe above \(t\) the difference of
the central contributions uses the same effective
weight \(w_a\) on both lists, and below \(t\)
it uses \(w_b\) on both. This follows by writing
\(g(z)-g(t)\) as an integral of the derivative.
Thus the weighted difference still has the sign
of the ordinary count difference. It is nonzero
since the central values are strictly separated,
and orthogonal to the same derivatives. One of
the minimizing lists therefore has a descending
motion, since locally its effective weight is
fixed and it stays on its own side. This contradicts
minimality. Hence \(z=t\) is feasible, and
replacing it by the entire block proves the claim.

\subsection{A continuous optimal joint choice}
For the first \(k\) ordinary power sums with fixed
positive rank weights on nonnegative entries, ranks
through \(k\) have a fixed zero pattern on each
fiber. In fact if one list has \(r<k\) positive
entries the fiber is a singleton. To see this,
compare its count with any other list. At \(k+1\)
successive alternating probes each list must
supply at least \(k\) positive entries, as in the
sign-count argument. The strictly increasing
common partial sums of weights preserve that sign
test.

For joint recovery through rank \(j\le k\) define
\(R_*\) to be the smallest achievable worst
two-sided factor at a particular input. Exactly
as in the equal-weight case its feasible centers
at factor \(R\ge1\) are the feasible lists in
the box
\[
             u_i/R\le Z_i\le R l_i
                            \qquad(1\le i\le j)
\]
with no other added bounds. The endpoints \(u_i,l_i\)
are continuous in the data by the theorem. Work
locally on a common compact interval, possible by
the first moment and the positive weights.

When all requested ranks are positive, the loss
\[
             \max_{i\le j}\max(u_i/Z_i,Z_i/l_i)
\]
is continuous. Compactness and Hausdorff continuity
give attainment and continuity of \(R_*\) there.
Choose the unique minimizer
of the next moment in the box at \(R=R_*\).
The theorem makes this an exact continuous
selection of minimax centers. At any data with
a requested zero rank choose the singleton
fiber. The selection is still continuous there
by compactness and uniqueness of that list.
For the ordinary elementary symmetric prefix
these conclusions apply after the continuous
change of data given by Newton's identities.

\section{An exact all-rank formula with prescribed masses}
\label{sec:omega-allweighted}
For nonnegative descending lists use the same
positive weight \(w_l\) at rank \(l\) on both
sides and match the weighted power sums of orders
\(1,\ldots,k\). Denote the supremal rank ratio by
\(F^w_j(n,k)\), and the optimal simultaneous
feasible two-sided factor through rank \(j\) by
\(\mathcal R^w_j(n,k)\). No normalization of \(w\)
is required.

\begin{theorem}\label{th:omega-allweighted}
Let \(1\le j\le k<n\). Partition the ordered
ranks into \(k+1\) nonempty consecutive blocks
\(I_0,\ldots,I_k\), with \(I_i=\{j\}\) for some
\(i<k\). Set \(h_l=\sum_{r\in I_l}w_r\).
Then
\[
              F^w_j(n,k)
                =\max_{(I_0,\ldots,I_k),i}
                              \frac{x_i(h)}{x_{i+1}(h)}
\]
in the notation of \eqref{eq:omega-height}. In
particular all these suprema are finite and attained.
If the weights are within factor \(K\) of each other,
then uniformly for every such prescribed vector
\[
 \begin{aligned}
       F^w_j(n,k)-1 &\asymp_K F_j(n,k)-1,\\
       \mathcal R^w_j(n,k)-1 &\asymp_K \mathcal R_j(n,k)-1 .
 \end{aligned}
\]
For \(j>k\) the ratio at rank \(j\) is unbounded and no
finite factor is possible in joint recovery. For
\(k\ge n\) the entire list is determined.
\end{theorem}

\subsection{Removing divergent entries without elementary sums}
We first prove that the ratio is bounded for \(j\le k\)
and explain the effect of preceding entries escaping
to infinity. Use the signed weighted count
\(H(t)=\sum_{X_l>t}w_l-\sum_{Y_l>t}w_l\),
whose sign agrees with that of the ordinary count
difference. It annihilates degrees below \(k\).

Suppose the first \(q<k\) entries of both lists
diverge along a sequence of pairs, with all
remaining entries bounded. Passing to a subsequence
let the remaining lists converge. Their limits
have matching weighted moments through order \(k-q\)
with the tail weights. To see this, separate \(H\)
into its first \(q\) terms from each side and
the rest. The former part \(H_0\) is supported
above a level \(R\) tending to infinity. It has
at most \(q-1\) sign changes by the ordinary
count bound. For a fixed \(0\le l<k-q\),
choose a polynomial
\[
              A(t)=\prod_{\nu}(1-t/z_\nu)
\]
with one root at each of these sign changes,
\(z_\nu\ge R\). Then \(A H_0\) has one weak sign,
so for some \(0\le\eta\le1\)
\[
                  \int_0^\infty t^l A(t)
                        (1-\eta t/R) H_0(t)\,dt=0
\]
by varying \(\eta\) between the endpoints.
If \(H_0=0\) take the multiplier to be one.
The same integral against the remaining part is
therefore zero by the full moment constraints.
As \(A(t)(1-\eta t/R)\to1\) uniformly on bounded
sets, passage to the limit proves the assertion.
For \(q=0\) this is immediate.

If the ratios were unbounded, scale to
\(Y_j=1,\ X_j\to\infty\), and pass to a subsequence
where the numbers of divergent entries \(q_X,q_Y\)
are fixed and all other entries converge.
We have \(q_X>q_Y,\ q_Y<j\). This discrepancy is
impossible. In fact take the smaller divergent count
\(q\), and rescale both lists by the maximum of
their entries after the first \(q\). This scale
tends to infinity. Pass to a further subsequence
to get new divergent counts, both at most \(q\).
If the new counts agree at \(q'\le q\), the limiting
bounded tails match through \(k-q'\) by the preceding
proof. One has strictly more positive entries than
the other: the list previously having just \(q\)
divergent entries now has at most \(q-q'\) positive
ones in its tail, while the other retains the entry
at rank \(q+1\). This contradicts the sign-count
criterion, since \(q-q'<k-q'\).
If the counts are still different, repeat with
their strictly smaller minimum. This process must
terminate. The same argument rules out different
divergent counts whenever the smaller one is
less than \(k\).

\subsection{The optimum has one singleton run at the marked rank}
Every partition in the theorem gives feasible
lists. On block \(l\) take \(x_l,x_{l+1}\)
on the two sides if \(l\) is even and interchange
them if \(l\) is odd. The weighted signed heights
are precisely those prescribed. Exchange the two
lists if necessary to achieve the correct orientation
at rank \(j\).

We argue by induction on \(j\). At \(j=1\)
scale a maximizing sequence to \(Y_1=1\);
the bound just proved gives compactness.
For \(j>1\) the formula for the shorter tails
at rank \(j-1\) and order \(k-1\) gives
\[
     F_j^w(n,k)>
         F_{j-1}^{(w_2,\ldots,w_n)}(n-1,k-1).
\]
Indeed add one large anchor on each side with
weight \(w_1\). The strict lifting proof of
Theorem~\ref{th:omega-ranklaw} applies directly:
multiplying the anchor term by its weight divides
the initial \(v\) by that weight, leaving the
derivative of the logarithmic gap unchanged.
Now scale to \(Y_j=1\) in a maximizing sequence.
Both divergent counts must agree and be less than
\(j\). Any positive common count would give a
limiting ratio bounded by the corresponding
shorter tail supremum, excluded by iteration of
the strict inequality. Thus there is a finite
maximizer.

We describe such a maximizer, including the case
\(j=1\). A marked location \(X_j\) or \(Y_j\)
cannot have zero net signed weight, since moving
all slots at that location slightly in the improving
direction would keep the moment identities.
Merge any other zero-net locations into neighboring
locations, without passing a marked point. There
are at least \(k+2\) remaining locations by the
Vandermonde bound. If \(k\) lie outside
\(0,X_j,Y_j\), move those and increase \(X_j\)
slightly by implicit inversion. Thus there are
exactly \(k+2\) locations including these three.
The weighted counts must alternate in sign on
their \(k+1\) intervals.

After orienting from the largest point, the
unequal ranks therefore form successive runs, on
which the two values are adjacent nodes in the
indicated alternating order. To verify this even
when a node carries slots of both lists, write
the two cumulative counts at each cut between
nodes. The ranks between these counts cross that
cut. No rank can cross two consecutive cuts
since the signs alternate. Thus the crossing
sets are nonempty consecutive intervals of ranks,
ordered from one cut to the next, and other ranks
are equal on the two lists. The weighted height
on a run is the sum of its slot weights.

Let the run containing rank \(j\) have index
\(i\). For \(i>0\) make that run just \(\{j\}\)
and distribute the freed and equal ranks into
adjacent runs on the appropriate sides, preserving
the order and retaining every other run's previous
slots. This is possible since \(i<k\) by positivity
of the smaller marked value. All other heights
weakly increase while \(h_i\) weakly decreases,
giving the desired comparison by the gap derivative
formula. For \(i=0\) keep only rank \(j\) in the
initial run, fill all subsequent ranks in the same
fashion, and delete the first \(j-1\) slots.
When \(j=1\) this already suffices. For \(j>1\)
we obtain a bound by the top ratio for the tail
weights starting at \(j\), matched through order
\(k\), hence also by that top ratio at order
\(k-j+1\). It has already been strictly improved
by the iterated lift. This proves the formula.

For \(k\ge n\), determination follows from the
same sign count. For \(j>k\), start with \(k\)
distinct positive anchors in both lists, and make
the remaining slots \(t\) in one and \(t^2\)
in the other. Adjust the first list's anchors by
implicit inversion, valid since their Jacobian is
a scaled Vandermonde. This proves unboundedness
as \(t\downarrow0\).

\subsection{Uniform estimates under bounded weight ratios}
Normalize so \(1\le w_i\le K\).
Each weighted height is between the corresponding
block length and \(K\) times that length. Thus
for the upper estimate of Theorem~\ref{th:omega-ranklaw}
all heights are at most \(Ks\), and heights before
the marked sector at most \(KM\), where \(M=k-i\).
In \eqref{eq:omega-rank-angles} we may replace
\(s\) in the first inequality by \(Ks\), at
a cost of at most \(\sqrt K\) in the constant.
In the second, \(M+\log(2KM)\le C_K M\).
Similarly \(\log(2Ks)\le C_K L\).
These comparisons give the same upper bounds
up to constants depending only on \(K\).

For the lower estimate use \(i=j-1\) and give
every preceding and marked sector just one slot.
Each of those sectors, having height at most \(K\),
has exit probability at least \(c_K/N\).
Indeed an initial point in the middle third of
the sector at level zero has a probability bounded
below in terms of \(K\) of staying in the middle
two thirds until rising past \(\log K+2\).
This proves the lower estimate for bounded \(L\)
by the sine identity, also when \(d=k-j+1<L\)
since then \(d\) is bounded. For \(d\ge L\)
and \(L\) larger than a sufficiently large multiple
of \(1+\log K\), use the same \(q\) enlarged
sectors as in \eqref{eq:omega-rank-longarc}.
Their heights are at least as large as before,
and \(q/2>\log K+1\), so the same path crosses
the marked wall. This gives the stated lower bound.

For \(d<L\) and \(s\) sufficiently large in
terms of \(K\), the iterated lift reduces the lower
bound to a weighted top ratio with order \(d\)
and length \(d+s\). Write \(D=\lceil K\rceil\)
and \(s'=\lfloor s/(2D)\rfloor\).
Take an unweighted optimal top profile for
\(F_1(d+s',d)\). Keep the first rank a singleton
and give each other block at least \(D\) times
its previous number of slots. There is room
since \(d\le\log(2s)\).
After division by the first weight all following
heights are at least the old heights, so the new
ratio is no smaller. The lower estimate from
\eqref{eq:omega-cosh} with \(\log(4s')=\log s+O_K(1)\)
again gives the required \(c_K s^{1/d}\) excess.

For the joint assertion, the proof of
Lemma~\ref{lem:omega-tail-rank} holds for weighted
counts. All count signs are unchanged, and the
lower bound one on the visible interval holds
since each weight is at least one. Every upper bound
on a count difference used there increases by
at most \(K\), using the common partial sums.
The conclusion follows with \(C_K\).
Apply the weighted plateau of Theorem~\ref{th:omega-boxes}
in the simultaneous choice argument, on a common
compact interval supplied by the first moment.
This proves the estimate for joint recovery in
the large-factor regime. In the other regime use
any feasible list as before. The lower estimates
follow at the last rank from the two-list bound,
completing Theorem~\ref{th:omega-allweighted}.

\section{Formal verification}
\label{sec:formal}
A large part of this paper has been formalized and proved in
Lean~4 \cite{Lean4} with Mathlib \cite{Mathlib} (Lean v4.37.0, Mathlib
v4.37.0). The sources are distributed with the paper in the
ancillary folder \texttt{anc/lean}. They consist of 53 modules. They
build from source without warnings, contain no \texttt{sorry} and
declare no axioms, and the audit file \texttt{Audit.lean} reports
that each of the five Lean theorems named below depends only on the three
standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. A machine-checked proof certifies that the
formal statement follows from the axioms. It does not certify that
the formal statement says what the paper says, nor that the result
is new. The coverage is uneven, and we record it theorem by theorem.
Throughout, the formal statements about $F$, $F_j$ and
$\mathcal R_j$ include the assertion that the supremum or infimum
in question exists.

\subsection{The largest root}
The theorem \texttt{O401.o401\_all} is the conjunction of 40
formal statements, which were written down before the proofs. It contains
Theorem~\ref{th:omega-endpoint} and the regimes of
Corollary~\ref{cor:omega-asymptotics}; the existence and uniqueness
of the ordered solutions, the finite formula, the count of systems
and the description of every maximizing pair by its multiplicities
and disjoint supports in Theorem~\ref{th:omega-exact}, including
the value at slack one; and
Theorem~\ref{th:omega-fixed}, in the form that only boundedly many
initial heights exceed one, that $k^2(F(k+s,k)-1)$ converges to a
positive limit given by a uniquely solvable limiting system, that
the limit at $s=1$ is $\pi^2/4$, and the stated asymptotics of the
limit as $s\to\infty$. Two further theorems, \texttt{O401.mainGoal\_cheb} and
\texttt{O401.mainGoal\_chebyshev\_eval}, restate the main bound with
Chebyshev polynomials.

The formal development also contains three statements that are not
proved in the text and are not used in it: the expansion
$F(k+s,k)=1+c_s/(k+1)^2+O_s(k^{-4})$ for fixed $s$; certified
numerical enclosures of $F(5,3)$, $F(7,4)$ and $F(12,8)$; and the
uniqueness of the optimal heights for $2\le k\le8$ and
$1\le s\le4$.

The following points of the text are not formalized: the
formula for the derivative of
$x_1$, and the error term in the comparison of the finite system
with the limiting system in Section~\ref{sec:omega-fixed}. The
constant $c_s$ is not defined in Lean; it is the limit whose
existence is asserted. The formal proof of the upper bound uses
Fej\'er and Bernstein inequalities where the text uses the maximum
principle, and it compares finite systems with each other where the
text compares them with the limiting solution.

\subsection{Curvature, uniqueness and ordering}
Theorems~\ref{th:omega-negative}, \ref{th:omega-mixed},
\ref{th:omega-exchange}, \ref{th:omega-strip}
and~\ref{th:omega-sorting} are not formalized, apart from the finite
range of uniqueness just mentioned.

\subsection{Other ranks and joint recovery}
For Sections~\ref{sec:omega-order} to~\ref{sec:omega-allweighted} there
are two theorems. Both are stated for positive rank weights
and integer exponents $1,\ldots,k$, which includes the unweighted
case.
\begin{itemize}
\item \texttt{O409.o409Elementary} has no hypotheses. It contains
the unboundedness for $j>k$ and the determination of the list for
$k\ge n$; the finite formula for $F_j(n,k)$ in the form
\eqref{eq:omega-rank-split}, with attainment, and the exact formula
with prescribed rank weights of Theorem~\ref{th:omega-allweighted};
the strict inequality $F_j(n,k)>F_{j-1}(n-1,k-1)$; the law of
Theorem~\ref{th:omega-ranklaw} in the range $m<L$ and that of
Theorem~\ref{th:omega-joint} in the range $d<L$; the feasible
estimator with factor $C(s+d)^{1/(2d)}$; Lemma~\ref{lem:omega-tail-rank}
and its weighted form; and, for the full fiber of weighted power
sums with exponents $1,\ldots,k$, connectedness and the common
plateau (Lemma~\ref{lem:omega-plateau}), which is the special case
of integer exponents of the last assertion of
Theorem~\ref{th:omega-boxes}. The formula of
Theorem~\ref{th:omega-order} in the form stated there and the bound
$F_j(n,k)\le j(n-j+1)$ are not formalized in that form.
\item \texttt{O409.o409\_of} proves the remaining statements, namely
Theorems~\ref{th:omega-ranklaw} and~\ref{th:omega-joint} in the
ranges $m\ge L$ and $d\ge L$, the comparison with the unrestricted
factor, and the comparison for weights within a bounded factor in
Theorem~\ref{th:omega-allweighted}, \emph{under the hypothesis} that
the seven inequalities listed below hold.
\end{itemize}
The hypotheses of \texttt{O409.o409\_of} are as follows. Let
$N=k+1$, let $h_0,\ldots,h_k\ge1$ be real heights, let $s$, $H$ and
$K$ denote real parameters, let $x(h)$ be the
solution of \eqref{eq:omega-height}, and write
$x_i=(1+\cos\theta_i)/2$ with
$0=\theta_0<\theta_1<\cdots<\theta_N=\pi$. There are absolute
constants $c,C>0$, and for each $K\ge1$ a constant $c_K>0$, such
that:
\begin{enumerate}
\item if $1\le b\le N$, $H\ge1$ and $h_l\le H$ for all $l\ge b$, then
$\theta_b\le C(b+\log(2H))/N$;
\item if $a\le k$, $H\ge1$ and $h_l\le H$ for all $l<a$, then
$\pi-\theta_a\le C(N-a+\log(2H))/N$;
\item if $h_l\le H$ for all $l$, then
$\theta_{i+1}-\theta_i\le C\log(2H)/N$ for $0\le i\le k$;
\item if $1\le M\le k$ and $h_l\le s$ for all $l\ge N-M$, then
$\pi-\theta_{N-M}\ge c(M/N)s^{-1/(2M)}$;
\item if $h_i\le K$, then $\theta_{i+1}-\theta_i\ge c_K/N$;
\item if $h_l=1$ for all $l<i$, then $\theta_i\ge i\pi/N$;
\item if $\log(2s)\ge16$, $q=\lfloor\log(2s)/8\rfloor$,
$\log K+1/2<q/2$, $i+q\le k$, $h_i\le K$ and $h_l\ge(s-1)/q$ for
$i<l\le i+q$, then $\theta_{i+1}-\theta_i\ge cq/N$.
\end{enumerate}
Here $(\theta_{i+1}-\theta_i)/\pi$ is the probability that Brownian
motion started at the origin leaves the star-shaped domain of
Section~\ref{sec:omega-ranklaw} through the $i$th sector or its
reflection. Items (1) to (4) are cases of
Lemma~\ref{lem:omega-rank-block}. Item (5) is the lower bound for a sector of bounded height
in Section~\ref{sec:omega-allweighted}, and item (6) is the
comparison with the domain of all heights one in
Section~\ref{sec:omega-ranklaw}.
Item (7) is \eqref{eq:omega-rank-longarc} with only those
properties of the heights assumed that its proof uses. The text
carries that proof out for $K=1$ in
Section~\ref{sec:omega-ranklaw} and for $q/2>\log K+1$ in
Section~\ref{sec:omega-allweighted}; the same path argument gives
the form stated here, because the path stays above height $q/2$,
while the wall of the marked sector descends to height
$\log h_i\le\log K$ at the middle of that sector. All seven are
proved in writing only. Item (6) is not used in the formal proof.

The remaining assertions of Theorem~\ref{th:omega-boxes}, on real
exponents, coordinate boxes, continuity, the unique minimizer,
contractibility and monotone paths, are not formalized, and neither
are the conformal representation and the lifting formula of
Section~\ref{sec:omega-ranklaw}.

In all the formal statements the orders of magnitude refer to the
excess of a factor over one, as in the text, and all constants are
existential.

\subsection{Checks of the formalization}
The fixed statements were compared with the written statements
before the proofs were written, and the completed developments were
compared with the fixed statements afterwards. These comparisons
were made by AI systems, some of them from a different provider than
the one that wrote the proofs. They are not a substitute for review
by human experts, which this paper has not yet had. For the present
distribution all 53 modules were rebuilt from source in one package
against a cached build of Mathlib; we did not rebuild Mathlib
itself.

\section{Open problems}
\label{sec:open}
\begin{enumerate}
\item \emph{Constants at other ranks.}
Theorems~\ref{th:omega-ranklaw} and~\ref{th:omega-joint} determine
$F_j(n,k)-1$ and $\mathcal R_j(n,k)-1$ up to absolute constants. Is
there an analogue of the endpoint law~\eqref{eq:omega-cosh} at every
rank, that is, an explicit function of $(j,k,s)$ asymptotic to these
quantities?
\item \emph{Uniqueness.} Theorem~\ref{th:omega-strip} shows that the
optimal heights are eventually unique for each fixed slack, and
they are unique for $s\le2$ \cite{Ahmed}. Are they
unique for all $k$ and $s$, and is there a closed description of the
optimal partition of $s-1$?
\item \emph{The cost of feasibility.} By
Theorem~\ref{th:omega-joint} a common feasible list costs at most a
constant factor in the excess. Is the cost asymptotically negligible,
that is, does the ratio of the two excesses tend to one in some
range?
\item \emph{Algorithms.} All our results concern the information in
the data. Anari, Oveis Gharan, Saberi and Srivastava \cite{AOSS}
give efficient algorithms for the largest root. Are there efficient
estimators that attain the orders of
Theorems~\ref{th:omega-ranklaw} and~\ref{th:omega-joint} at interior
ranks?
\item \emph{Inexact data.} How do the laws change when the power
sums are known only approximately?
\item \emph{Formalization.} The seven angle inequalities on which
the formal proofs of Theorems~\ref{th:omega-ranklaw}
and~\ref{th:omega-joint} depend are proved here by harmonic measure.
Formalizing them would make those proofs unconditional.
\end{enumerate}

\section*{Statement on the use of artificial intelligence}
This research was carried out with extensive assistance from
artificial-intelligence systems, principally OpenAI Codex. Most of
the conjectures and of the mathematical proofs were generated by
artificial-intelligence systems. The human author chose the initial
research goals, took part in a number of research decisions, and
provided intuitive suggestions during the course of the work. In
addition, the first draft of this manuscript and the Lean
formalization were produced by artificial-intelligence systems
(Antigravity and Claude).

\end{document}